\documentclass[12pt,english]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{geometry}
\usepackage{babel}
\usepackage{mathtools}
\usepackage{amsthm}
\usepackage{amssymb}
\usepackage[unicode=true,pdfusetitle,
 bookmarks=true,bookmarksnumbered=false,bookmarksopen=false,
 breaklinks=false,backref=false,hidelinks]
 {hyperref}

\makeatletter
\numberwithin{equation}{section}
\numberwithin{figure}{section}
\theoremstyle{plain}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\theoremstyle{plain}

\date{}
\usepackage{tikz-cd}
\IfFileExists{libertine.sty}{\usepackage[tt=false]{libertine}}{}
\usepackage[parfill]{parskip}
\def\thm@space@setup{%
  \thm@preskip=10pt plus 2pt minus 2pt
  \thm@postskip=10pt plus 2pt minus 2pt
}
\usepackage{enumitem}
\setlist[itemize]{noitemsep,topsep=5pt}

\usepackage{titlesec}
\usepackage{titletoc}
\titleformat{\section}{\large\bfseries\filleft}{\thesection}{1em}{}[{\titlerule[0.8pt]}]
\titleformat{\part}[block]
  {\normalfont\Large\bfseries\raggedright}
  {}{0pt}{}
\titlespacing*{\part}{0pt}{3.5ex plus 1ex minus .2ex}{1.5ex}

\titlecontents{part}
  [0pt]
  {\addvspace{.9em}\bfseries}
  {}
  {}
  {}
\titlecontents{section}
  [1.5em]
  {\setlength{\parfillskip}{0pt plus 1fil}\contentsmargin{0pt}}
  {\contentslabel{1.75em}}
  {}
  {\titlerule*[.6pc]{.}\hspace*{1.2em}\makebox[0pt][r]{\thecontentspage}}

\newenvironment{ack}{\textit{Acknowledgements.}}{}
\renewcommand\labelenumi{(\roman{enumi})}
\renewcommand\theenumi\labelenumi

\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\ch}{char}

\DeclareMathOperator{\Fr}{Fr}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\rk}{rk}

\DeclareMathOperator{\len}{len}

\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Tr}{Tr}

\makeatother

\global\long\def\A{\mathbb{A}}%
\global\long\def\C{\mathbb{C}}%
\global\long\def\E{\mathbb{E}}%
\global\long\def\F{\mathbb{F}}%
\global\long\def\P{\mathbb{P}}%
\global\long\def\Q{\mathbb{Q}}%
\global\long\def\O{\mathcal{O}}%
\global\long\def\Z{\mathbb{Z}}%
\global\long\def\ep{\varepsilon}%
\global\long\def\wangle#1{\left\langle #1\right\rangle }%
\global\long\def\ol#1{\overline{#1}}%
\global\long\def\mc#1{\mathcal{#1}}%
\global\long\def\et{\textup{ét}}%

\begin{document}

\title{A statistical proof of the Weil conjectures}
\author{X.X.X.\\[0.3em]}
\hypersetup{
  bookmarksdepth=2,
  pdftitle={A statistical proof of the Weil conjectures},
  pdfauthor={X.X.X.}
}
\newcommand{\ct}{\mathrm{fix}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\tagref}[1]{\cite[\href{https://stacks.math.columbia.edu/tag/#1}{Tag~#1}]{Stacks}}
\setcounter{tocdepth}{1}
\titleformat{\subsection}[block]{\normalfont\itshape}{\arabic{subsection}.}{.35em}{}
\titlespacing*{\subsection}{0pt}{1.2ex plus .3ex minus .2ex}{.3ex}
\newcommand{\roomforheading}{\par\ifnum\value{section}>1\relax\ifdim\dimexpr\pagegoal-\pagetotal\relax<4\baselineskip\newpage\fi\fi}
\AddToHook{cmd/section/before}{\roomforheading}
\AddToHook{cmd/subsection/before}{\roomforheading}
\maketitle
\begin{abstract}
We give a proof of the Weil conjectures for smooth projective varieties over finite fields without using a Weil cohomology theory. We deduce the trace formula we need from the classical theory of Jacobians of curves.

A computation of the variance of the number of rational points on a random hypersurface section shows that, on a suitable non-empty open subset of the space of smooth sections, only the middle term in the point count can vary. A fourth moment estimate allows us to account for the singular members of a general pencil. Our main new ingredient is a method for obtaining square root cancellation in sums of traces over the members of a pencil by applying essentially the same variance computation to the correlations of a function with its affine translates.
\end{abstract}
\tableofcontents{}
\section{Introduction}\label{sec:intro}
Weil famously conjectured in \cite{Weil} that the zeta function of a smooth projective variety over a finite field is rational and satisfies a functional equation and an analogue of the Riemann hypothesis. Dwork \cite{Dwork} subsequently proved rationality, and Grothendieck's interpretation of the zeta function in terms of the action of Frobenius on étale cohomology \cite{Groth} reduced the Riemann hypothesis to bounding the absolute values of the eigenvalues of this action. Deligne established the required bounds in \cite{DI} (see also \cite{D,Laumon}).

In this paper, we give a proof of the Weil conjectures without using a Weil cohomology theory. The main idea is to study the distribution of the number of rational points on a random hypersurface section.

More precisely, let $X\subset\P^n_{\F_q}$ be smooth and projective of pure dimension $d\ge 2$ and let $Q=q^m$. Fix $D\ge 3$ and denote by $H$ the section of $X$ cut out by a random homogeneous form of degree $D$ over $\F_Q$. Here, we choose the coefficients independently and uniformly, so in particular we allow the zero form, in which case $H=X$. Writing $\#X$ and $\#H$ for the number of $\F_Q$-points of $X$ and $H$, respectively, we have
\begin{equation}\label{eq:introvariance}
\E\#H=\frac{\#X}{Q}\quad\text{and}\quad
\Var(\#H)=\left(1-\frac{1}{Q}\right)\frac{\#X}{Q}.
\end{equation}
Indeed, a given point of $X(\F_Q)$ lives on $H$ with probability $1/Q$, and the conditions of vanishing at two distinct points are independent.

In view of the first equality of \eqref{eq:introvariance}, it is natural to try to prove the Weil conjectures by induction on the dimension. There is a slight issue with this approach. Even if we restrict ourselves to the smooth sections, the Weil conjectures for each individual $H$ say nothing a priori about how the reciprocal roots and poles of its zeta function vary with $H$.

It turns out that the second equality of \eqref{eq:introvariance} severely restricts this variation. For example, suppose $X$ is a geometrically connected threefold. Then, the standard deviation of $\#H$ is $O(Q)$, and the same upper bound holds if we restrict to any fixed non-empty open subset of the space of forms. On the other hand, if $H$ is a smooth surface, the induction hypothesis gives
\[
\#H=1-\sum_i\alpha_i+\sum_j\beta_j-Q\sum_i\alpha_i+Q^2,
\]
where $|\alpha_i|=\sqrt Q$ and $|\beta_j|=Q$. Here, both the $\alpha_i$ and the $\beta_j$ depend a priori on $H$. Since we carry out the induction in families, we may restrict ourselves to a non-empty open subset of the space of smooth sections on which the numbers of $\alpha_i$ and $\beta_j$ are constant. In particular, $\sum_j\beta_j=O(Q)$, so that
\[
\Var\left(\sum_i\alpha_i\right)\ll \frac{\Var(\#H)+Q^2}{(Q+1)^2}\ll 1.
\]
Note that this saves a factor of $Q$ over the trivial bound. In fact, we will see in Lemma \ref{lem:detect} that if $\sum_i\alpha_i$ varies with $H$, then its variance is $\gg Q$ for infinitely many $m$. Thus, in the above expression for $\#H$, only $\sum_j\beta_j$ can vary.

More generally, we show in Lemma \ref{lem:middle} that on a suitable non-empty open subset of the space of sections, the only term in the point count which can vary is the one of weight $d-1$, i.e. the sum, up to sign, of the reciprocal roots or poles of absolute value $Q^{(d-1)/2}$. Note that the bound of $O(Q^{(d-1)/2})$ for the standard deviation coming from \eqref{eq:introvariance} is precisely the bound given by the Riemann hypothesis for this remaining term.

We now state the result more precisely. Let $X$ be a smooth projective variety of pure dimension $d$ over $\F_q$, $p=\ch\F_q$, and $Q=q^m$. We allow $d=0,1$ as well and continue to write $\#X$ for $\#X(\F_Q)$ when the field is clear from context. Let
\[
Z_X(t)=\exp\left(\sum_{m\ge 1}\#X(\F_{q^m})\frac{t^m}{m}\right)
\quad\text{and}\quad
e(X)=\sum_{i=0}^d(-1)^i\chi(X,\Omega_X^i),
\]
where $\chi$ denotes the coherent Euler characteristic. As usual, $e(X)$ is the self-intersection number of the diagonal in $X\times X$ (see Section \ref{sec:complex}).

\begin{thm}\label{thm:main}
There are polynomials $P_i\in\Z[t]$ with $P_i(0)=1$ for $0\le i\le 2d$ such that
\[
Z_X(t)=\prod_{i=0}^{2d}P_i(t)^{(-1)^{i+1}}.
\]
Moreover, the following hold.
\begin{enumerate}
\item Every reciprocal root of $P_i$ has absolute value $q^{i/2}$ under every complex embedding.
\item If the lengths of the orbits of Frobenius on the geometric components of $X$ are $h_1,\ldots,h_r$, then $P_0(t)=\prod_{j=1}^r(1-t^{h_j})$. For $i<d$, we have $P_{2d-i}(t)=P_i(q^{d-i}t)$.
\item We have $\sum_i(-1)^i\deg P_i=e(X)$ and
\[
Z_X(1/(q^dt))=\pm q^{de(X)/2}t^{e(X)}Z_X(t).
\]
\item Let $Y$ be a smooth projective variety over a number field, and fix an embedding of the number field into $\C$. For all but finitely many primes of the number field, if $X$ is the reduction of $Y$ at the prime in question, then $\deg P_i$ is the $i$th Betti number of $Y(\C)$.
\end{enumerate}
\end{thm}

Although we do not use a Weil cohomology theory, we do construct $\ell$-adic representations $V_i(X)$ of $\Gal(\ol{\F}_q/\F_q)$ such that
\[
P_i(t)=\det(1-t\Fr_q\mid V_i(X)),
\]
where $\ell\ne p$ is a prime and $\Fr_q$ is the $q$-power Frobenius. In fact, to deduce the assertion about variation from \eqref{eq:introvariance}, we need to construct the $V_i(X)$ in families over a non-empty open subset of the parameter space (see Proposition \ref{prop:induction}). We do not need functoriality for arbitrary morphisms, a Künneth formula, or cycle class maps.

We use standard results on finite étale covers, curves, and abelian varieties, including the existence of the relative Jacobian. In Sections \ref{sec:marked} and \ref{sec:local}, we deduce the trace formula on an open subset of a line and the duality statement we need from the corresponding results for Jacobians of curves. In particular, we do not assume any results on the cohomology of étale sheaves. We use coherent cohomology in computing $e(X)$ and singular cohomology in proving (iv).

\pdfbookmark[2]{The mean for a surface}{outline1}
Next, we briefly describe the structure of the proof in the case of a smooth projective geometrically connected surface $X$. We assume the Weil conjectures for curves for the purposes of this discussion, although we will also deduce the curve case from Theorem \ref{thm:line}.

Fix a projective embedding of $X$, let $\P^N$ be the space of degree $D$ forms in the ambient projective space up to scaling, and denote by $C_t$ the curve cut out on $X$ by $t\in\P^N$. Let $U\subset\P^N$ be the open subset parametrizing smooth curves. Note that these curves are geometrically connected by Bertini irreducibility and constancy of the number of geometric components in a smooth proper family.

For $t\in U(\F_Q)$, write
\begin{equation}\label{eq:smoothintro}
\#C_t=1+Q-a_m-b_t,
\end{equation}
where $a_m$ is the trace of the $Q$-power Frobenius on the part of the rational Tate module $V_\ell\Jac(C_t)$ fixed as $t$ varies and $b_t$ is the trace on the quotient. More precisely, the $\ell^n$-torsion of the relative Jacobian is finite étale over $U$ for each $n$, so that we have an action of the fundamental group of $U$ on $V_\ell\Jac(C_t)$. We take the subspace fixed by the geometric fundamental group, which explains the independence of $a_m$ from $t$.

For example, suppose $X=E\times\P^1$ for $E$ an elliptic curve. Then, projection onto $E$ induces a finite map $C_t\to E$ and the composition
\[
V_\ell E\to V_\ell\Jac(C_t)\to V_\ell E
\]
of pullback and pushforward is multiplication by the degree of this map. Thus, $V_\ell E$ injects into $V_\ell\Jac(C_t)$, and its image is fixed since the map comes from the same projection for every $t$.

We now average \eqref{eq:smoothintro} over $t\in U(\F_Q)$. This amounts to conditioning our random section $H$ in \eqref{eq:introvariance} to be a smooth curve, since each point of $U(\F_Q)$ has $Q-1$ representatives. We are discarding a proportion $O(1/Q)$ of the forms, so that by Cauchy--Schwarz,
\[
\left|\E_t\#C_t-\frac{\#X}{Q}\right|\ll Q^{-1/2}\sqrt{\Var(\#H)}\ll 1.
\]
On the other hand, averaging picks out the trace on the fixed part up to $O(1)$ by \eqref{meanR}, i.e. $\E_t b_t=O(1)$. Combining the two estimates gives
\[
\#X=Q^2-Qa_m+O(Q).
\]
Note that we have recovered the term of weight three in the point count of $X$. However, even if we knew the average of $b_t$ exactly, our bound for the error coming from discarding the singular curves is already as large as the term of weight two we would like to determine.

To get around this, take a general line $L\subset\P^N$ defined over $\F_Q$ and let $B_L$ be the base locus of the corresponding pencil. A point of $X$ away from $B_L$ lives on exactly one member of the pencil, while a point of $B_L$ lives on all $Q+1$ members. Thus, we have the exact equality
\begin{equation}\label{count}
\#X=\sum_{t\in L(\F_Q)}\#C_t-Q\#B_L.
\end{equation}
The contribution of $a_m$ from the smooth members is $-Qa_m+O(\sqrt Q)$, as expected. On the other hand, the Weil bound for curves gives $b_t=O(\sqrt Q)$, so that summing this bound over the pencil gives $O(Q^{3/2})$. To recover the term of weight two, we need to save a factor of $\sqrt Q$ in this sum.

\pdfbookmark[2]{The variance of the correlations}{outline2}
We use essentially the same variance computation as in \eqref{eq:introvariance}. For the purposes of this discussion, suppose that the traces $b_t$ are real and that the quotient defining $b_t$ has no fixed part on a general pencil. The latter follows from Lemmas \ref{lem:linefixed} and \ref{lem:split}, but we have to be a bit careful since we use the cancellation estimate itself in proving Lemma \ref{lem:split}. In the proof of Theorem \ref{thm:doubling}, we first normalize to have weight zero and reduce to a simple non-constant representation, which automatically has no fixed part. Taking its direct sum with its dual then gives real traces.

Choose an affine coordinate on $L$ and put $f(x)=b_x/\sqrt Q$ for $x\in\F_Q$ with $C_x$ smooth and $f(x)=0$ otherwise. For $a,b\in\F_Q$, let
\[
c(a,b)=-\sum_{x\in\F_Q}f(x)f(ax+b).
\]
For any fixed $a$, we have
\begin{equation}\label{eq:introsquare}
\sum_{b\in\F_Q}c(a,b)=-\left(\sum_{x\in\F_Q}f(x)\right)^2.
\end{equation}
Note that the right-hand side is independent of $a$. The advantage of introducing $a$ is that, for $x\ne x'$, the map $(a,b)\mapsto (ax+b,ax'+b)$ is a bijection of $\F_Q^2$. Thus, choosing $a,b$ independently and uniformly at random, we have
\[
\Var_{a,b}(c(a,b))=\sum_{x\in\F_Q}|f(x)|^2\Var_y(f(y))\ll Q,
\]
where we used that $f$ is bounded independently of $Q$.

A priori, this gives no information about the mean of $c(a,b)$, which by \eqref{eq:introsquare} is $-Q^{-1}(\sum_x f(x))^2$. For example, if $f$ is identically one, the variance is zero and the mean is $-Q$.

It is here that we use an observation of Alpöge \cite[p.~3, footnote 3]{A} concerning the sign of the middle term in a trace formula. In the argument of Alpöge, as developed in \cite{Alder,Zhang}, one cuts a large Cartesian power by an auxiliary hypersurface and applies Parseval repeatedly (see also \cite{LeBlanc}). In our case, it suffices to work with lines in the affine plane.

Indeed, in the absence of a fixed part, the trace formula on an open subset of a line expresses $\sum_x f(x)$ as the negative of a trace. Applying the same formula on the line $y=ax+b$ to the product $f(x)f(y)$ expresses $c(a,b)$ as a trace for general $a,b$, which explains the choice of sign in its definition. In particular,
\[
c(a,b)-\E c(a,b)=c(a,b)+\frac{1}{Q}\left(\sum_x f(x)\right)^2
\]
is the trace on a \emph{direct sum}. Thus, if an eigenvalue occurs in both summands, its multiplicities add.

In Lemma \ref{lem:plane}, we show that the second moment bound for this trace over all finite extensions implies that each eigenvalue contributing to $c(a,b)$ has absolute value at most $\sqrt Q$ for general $a,b$. Now, suppose that an eigenvalue contributing to $\sum_x f(x)$ has absolute value $q^{1/2+\ep}$ for some $\ep>0$. Fixing a general $a$ and summing over $b$ in \eqref{eq:introsquare} recovers the square of this eigenvalue, since the $O(1)$ exceptional values of $b$ contribute only $O(Q)$. Passing to a pure constituent of the representation giving rise to $c(a,b)$ and normalizing to have weight zero, we obtain another sum of the same type with an eigenvalue of absolute value at least
\[
\frac{(q^{1/2+\ep})^2}{\sqrt q}=q^{1/2+2\ep}.
\]
Iterating gives a contradiction to the trivial bound of $q$. We refer to this argument, carried out in Section \ref{sec:doubling}, as \emph{correlation doubling}.

\pdfbookmark[2]{The fourth moment and the singular members}{outline3}
It remains to account for the singular members of the pencil. In fact, Theorem \ref{thm:line} gives a candidate for the value of $b_s$ at each missing point $s$, namely the trace of Frobenius on the inertia coinvariants of the quotient defining $b_t$. With these choices, we have
\[
-\sum_{t\in L(\F_Q)}b_t=\tr(K_L),
\]
where $K_L$ is a space on which the $Q$-power Frobenius has eigenvalues of absolute value $Q$ and $\tr$ denotes its trace. Denote by $\ep_s$ the difference between $\#C_s$ and the value predicted by \eqref{eq:smoothintro}. Then, by \eqref{count},
\begin{equation}\label{eq:surfaceintro}
\#X=(Q+1)(1+Q-a_m)+\tr(K_L)-Q\#B_L+\sum_s\ep_s,
\end{equation}
where the sum runs over the rational singular members of $L$.

We claim that to prove $\ep_s=0$ for every rational singular member of a good pencil, it suffices to have
\[
\E_L\sum_s|\ep_s|=o(Q),
\]
where $L$ varies over the good pencils, i.e. over a suitable non-empty open subset of the Grassmannian. As before, Cauchy--Schwarz and \eqref{eq:introvariance} only give $O(Q)$. However, since $D\ge 3$, the conditions of vanishing at any \emph{four} distinct points are independent. Indeed, we can find a cubic vanishing at three of the points and non-vanishing at the fourth by simply taking a product of three linear forms. Consequently, by Lemma \ref{lem:moments}, we have
\[
\E\left|\#H-\frac{\#X}{Q}\right|^4\ll Q^2.
\]
Now, a random member of a random pencil is uniform in $\P^N(\F_Q)$ and is singular with probability $O(1/Q)$. Thus, by Hölder's inequality,
\[
\E_L\sum_s\left|\#C_s-\frac{\#X}{Q}\right|
\ll (Q+1)Q^{-3/4}(Q^2)^{1/4}\ll Q^{3/4}.
\]
We can restrict to good pencils by positivity since these have density $1-O(1/Q)$. Each has $O(1)$ singular members, and the predicted count for each is $\#X/Q+O(\sqrt Q)$ by Theorem \ref{thm:line}. This gives the desired saving (see Lemma \ref{lem:omitted}).

It follows from \eqref{eq:surfaceintro} that the mean absolute deviation of $\tr(K_L)-Q\#B_L$ is $O(Q^{3/4})$. Since both terms have weight two, by Lemma \ref{lem:detect} we may replace each by the trace on its fixed part without changing the difference. The fixed part of the permutation representation on the base points is one-dimensional since the incidence of a point on $X$ and a pencil containing it in its base locus is geometrically irreducible. Thus, we have
\begin{equation}\label{eq:surfbase}
\tr(K_L)-\tr(K^{\ct})=Q(\#B_L-1),
\end{equation}
where we are now taking the fixed part as the pencil varies.

In particular, $\sum_s\ep_s$ is independent of $L$. Moreover, by Proposition \ref{prop:raw}, any two good pencils containing $s$ give the same value of $\ep_s$. Fixing a singular member $s$ of one such pencil, we compare the average over all good pencils with the average over those containing $s$. In the latter average, $\ep_s$ occurs with probability one. The contribution from the other members changes by $O(Q^{-1}\max_t|\ep_t|)$, which uses the fact that the discriminant has no linear component (see Lemmas \ref{lem:disc} and \ref{lem:averages}). Choosing $s$ for which $|\ep_s|$ is maximal gives the desired vanishing for $Q$ sufficiently large.

Substituting \eqref{eq:surfbase} into \eqref{eq:surfaceintro}, we obtain
\[
\#X=1-a_m+\left(Q+\tr(K^{\ct})\right)-Qa_m+Q^2.
\]
For example, consider a general pencil of plane cubics. After extending the field so that all nine base points are rational, \eqref{eq:surfbase} accounts for the eight copies of $Q$ in $\tr(K_L)$ needed to cancel all but one of the nine copies coming from the base locus.

Returning to the example of a threefold, we have now expressed the middle term $\sum_j\beta_j$ of a general surface section as $Q+\tr(K^{\ct})$. The advantage of this expression is that we can let the surface vary as well. Indeed, by Lemma \ref{lem:spread}, taking the fixed part as the pencil of curves varies gives a representation on an open subset of the space of surfaces. We can therefore repeat the argument with this representation in place of the Tate module of the Jacobian.

We carry out the induction in Section \ref{sec:pencil}. For (iii), we work modulo primes dividing the number of singular members of a general pencil and vary $D$ (see Sections \ref{sec:local} and \ref{sec:euler}). Finally, we prove (iv) in Section \ref{sec:complex}.

\begin{ack}
I would like to thank Whetham Stielau for letting me use his ChatGPT, Claude, and Gemini subscriptions.
\end{ack}

\section{Sums on a line}\label{sec:lines}

We first record a few elementary facts about power sums. We will use them both in proving cancellation on a line and in recovering the zeta function from the point counts. Since we will be choosing general pencils, it will be convenient to have the freedom to work over sufficiently large extensions of $\F_q$. Lemma \ref{lem:small} explains why we can do this.

\begin{lem}\label{lem:powers}
Let $u_m=\sum_\alpha c_\alpha\alpha^m$, where the $\alpha$ are distinct non-zero complex numbers and the sum is finite. We take $c_\alpha=0$ if $\alpha$ does not occur in the sum.
\begin{enumerate}
\item If $u_m=o(R^m)$ for some $R>0$, then $c_\alpha=0$ for every $\alpha$ with $|\alpha|\ge R$.
\item Suppose $u_m\ge 0$ for all $m$ and $u_m$ is not identically zero. If $R$ is the largest absolute value of an $\alpha$ with $c_\alpha\ne 0$, then $c_R>0$.
\end{enumerate}
\end{lem}
\begin{proof}
For $\alpha$ of largest absolute value among the terms with non-zero coefficient, we have
\[
\lim_{M\to\infty}\frac1M\sum_{m=1}^M\frac{u_m}{\alpha^m}=c_\alpha
\]
by summing geometric series. This gives (i). For (ii), replacing $\alpha$ by $R$ in the above limit gives $c_R$, which by the triangle inequality is at least $|c_\alpha|$.
\end{proof}

\begin{lem}\label{lem:small}
Let $X$ be a scheme of finite type over $\F_q$. Suppose that $u_m=\sum_\alpha c_\alpha\alpha^m$ as above, with $c_\alpha\in\Z-\{0\}$, agrees with $\#X(\F_{q^m})$ for all sufficiently large $m$. Then, the $\alpha$ are algebraic integers, the coefficients $c_\alpha$ are constant on Galois orbits, and $u_m=\#X(\F_{q^m})$ for all $m\ge 1$.
\end{lem}
\begin{proof}
Suppose there are $r>0$ terms. The vectors
\[
(u_m,\ldots,u_{m+r-1})\in\Z^r
\]
for $m$ sufficiently large generate a full lattice. Indeed, the matrix with rows any $r$ consecutive such vectors is the product of a Vandermonde matrix, the diagonal matrix with entries $c_\alpha\alpha^m$, and the transpose of the Vandermonde matrix. Now, consider the endomorphism of $\C^r$ given by
\[
(1,\alpha,\ldots,\alpha^{r-1})\mapsto\alpha(1,\alpha,\ldots,\alpha^{r-1})
\]
on the basis indexed by the $\alpha$. Since this maps $(u_m,\ldots,u_{m+r-1})$ to $(u_{m+1},\ldots,u_{m+r})$, it preserves the above lattice. Thus, its eigenvalues are algebraic integers. Applying any Galois automorphism and using Lemma \ref{lem:powers} gives the second assertion.

In particular, $u_m\in\Z$ for every $m$, which is also clear if $r=0$. For any prime $l$, we have
\[
u_{lm}\equiv u_m^l\equiv u_m\bmod l.
\]
On the other hand, $\Gal(\F_{q^{lm}}/\F_{q^m})$ acts on $X(\F_{q^{lm}})$ with orbits of length $1$ or $l$, so the point counts satisfy the same congruence. For a fixed $m$, the hypothesis gives equality at $lm$ for all sufficiently large primes $l$. Thus, $u_m-\#X(\F_{q^m})$ is divisible by infinitely many primes.
\end{proof}

Throughout the proof, we fix a prime $\ell\ne p$ and an isomorphism $\ol{\Q}_\ell\cong\C$. We write $F=\Fr_q$ for the arithmetic Frobenius, which raises coordinates to the $q$th power. If $V$ is a finite-dimensional vector space over a finite extension of $\Q_\ell$ with an invertible action of $F$, write $\tr(V)=\Tr(F^m\mid V)$. We denote by $V(i)$ the $i$th cyclotomic twist, so $\tr(V(i))=Q^i\tr(V)$.

\begin{prop}\label{prop:zeta}
To prove the finite field assertions of Theorem \ref{thm:main}, it suffices to construct spaces $V_i(X)$ as above, $0\le i\le 2d$, such that for all sufficiently large $m$,
\begin{equation}\label{goal}
\#X=\sum_{i=0}^{2d}(-1)^i\tr(V_i(X)),
\end{equation}
with the following properties.
\begin{enumerate}
\item The eigenvalues on $V_i(X)$ have absolute value $q^{i/2}$ under the fixed isomorphism.
\item $V_0(X)$ is the permutation representation on the geometric components of $X$, and $V_{2d-i}(X)=V_i(X)(d-i)$ for $i<d$.
\item $\rho(X)\coloneqq\sum_i(-1)^i\dim V_i(X)=e(X)$.
\end{enumerate}
\end{prop}
\begin{proof}
Observe that two occurrences of the same eigenvalue in \eqref{goal} necessarily have the same sign. By Lemma \ref{lem:small}, \eqref{goal} holds for every $m$ and the eigenvalues are algebraic integers. In a given Galois orbit take an element $\alpha$ of largest absolute value, say $q^{i/2}$. Then, for any Galois automorphism $\sigma$,
\[
\sigma(\alpha)\sigma(\ol\alpha)=\sigma(\alpha\ol\alpha)=q^i.
\]
Since neither factor has absolute value larger than $q^{i/2}$, both have absolute value $q^{i/2}$. Thus, $P_i(t)=\det(1-tF\mid V_i(X))$ lives in $\Z[t]$. Taking logarithms gives the desired factorization.

Complex conjugation in degree $i$ and (ii) give a bijection, with multiplicities, between the eigenvalues $\alpha$ in degree $i$ and $q^d/\alpha$ in degree $2d-i$. Substituting $1/(q^dt)$ in the product for $Z_X$ therefore gives $ct^{\rho(X)}Z_X(t)$ for some constant $c$. Applying the same substitution again gives $c^2=q^{d\rho(X)}$. The description of $P_0$ follows by considering the cycles of $F$.
\end{proof}

Note that even before verifying (iii), the dimensions of all the $V_i(X)$ are determined by the point counts, by (i) and Lemma \ref{lem:powers}. We will use this when varying $\ell$ in the computation of $\rho(X)$.

\subsection{Representations on an open subset of projective space.}

By a representation $V$ on a connected scheme $U$, we mean a continuous finite-dimensional representation of $\pi_1^{\et}(U)$ over a finite extension of $\Q_\ell$. Equivalently, we can choose a lattice and work with a compatible system of finite étale covers with module structure, and then invert $\ell$. Indeed, the image of the fundamental group is compact, so the sum of the translates of any lattice is a stable lattice. We suppress the choice of geometric base point. For $x\in U(\F_Q)$, write $\tr(V_x)$ for the trace of the $Q$-power Frobenius on the fiber at $x$.

Suppose for now that $U$ is a non-empty open subset of $\P^N$ over $\F_q$. As in the example of a pencil of curves in the introduction, we would like to separate out the part of $V$ which is constant as the point of $U$ varies. There are a priori two ways of doing this. We can take the largest constant subrepresentation or the largest constant quotient.

More precisely, writing $\pi=\pi_1^{\et}(U_{\ol{\F}_q})$, these are the geometric invariants and coinvariants
\[
V^{\ct}=V^\pi\quad\text{and}\quad
V_\pi=V/\wangle{gv-v\colon g\in\pi,\ v\in V}
\]
respectively. We will refer to $V^{\ct}$ as the fixed part of $V$. Here, constant means that $\pi$ acts trivially, so that Frobenius can still act non-trivially. We will see in Section \ref{sec:doubling} that for the representations we are interested in, the natural map $V^{\ct}\to V_\pi$ is an isomorphism.

Shrinking $U$ does not change either space, since a connected finite étale cover of a normal integral scheme remains connected on a dense open subset.

We say that $V$ is \emph{pure of weight $w$} if for every $m\ge 1$ and $x\in U(\F_Q)$, the eigenvalues on $V_x$ have absolute value $Q^{w/2}$. We allow $w$ to be real. If $V$ is pure, so are all its subquotients, including $V^{\ct}$ and $V_\pi$. To reduce to weight zero, we may assume that $V\ne 0$. We take a closed point of degree $h$ and let $\alpha$ be an eigenvalue of $F^h$ there. An $h$th root of $\alpha$ is an $\ell$-adic unit of absolute value $q^{w/2}$, so its inverse determines a continuous character of $\Gal(\ol{\F}_q/\F_q)$. Tensoring by this character gives the desired normalization.

We will frequently restrict a representation to a general line. Here and below, a general choice means any choice in a suitable non-empty Zariski open subset of the parameter space, which in particular can be made over all sufficiently large finite extensions.

\begin{lem}\label{lem:linefixed}
For $N\ge 1$, the fixed part of $V|_{L\cap U}$ agrees with $V^{\ct}$ for a general line $L\subset\P^N$. The same holds for coinvariants.
\end{lem}
\begin{proof}
By duality, it suffices to prove the assertion about invariants. If $V$ is constant, there is nothing to prove. Otherwise, working in a basis of a stable lattice, we can choose finitely many $g\in\pi$ so that the corresponding equations $(g-1)v=0$ cut out $V^{\ct}$. Choose $a$ large enough so that some minor of size $\codim V^{\ct}$ of the matrix of these equations is non-zero modulo $\ell^a$. Thus, it suffices to preserve the image of geometric monodromy modulo $\ell^a$.

Consider the cover of bases of the lattice modulo $\ell^a$. Since the image of one basis under an automorphism determines the automorphism, it suffices to show that a connected component $Y$ of this cover over $\ol{\F}_q$ remains connected upon restriction to a general line.

Indeed, consider the incidence of pairs of points of $Y$ with distinct images in $U$, together with a line containing both images. Since the two images determine a unique line, this incidence is isomorphic to an open subset of $Y\times Y$. In particular, its fiber over the generic line is integral.

Suppose the smooth curve obtained by restricting $Y$ to the generic line had more than one geometric component. Then, we could divide the pairs in the above fiber into two classes according to whether the points live on the same geometric component or on distinct geometric components. Both classes are non-empty since each component dominates the open line. Moreover, both are open and closed, and the decomposition is Galois invariant, contradicting integrality. We conclude by spreading out geometric irreducibility \tagref{0559}.
\end{proof}

\subsection{Two trace formulas.}

Let $U=\P^1-S$, where $S$ is a non-empty finite set of geometric points stable under Frobenius. We write $|S|$ for the number of geometric points and $\#S(\F_Q)$ for the number fixed by $F^m$. For each $s\in S$, take the inertia group $I_s\subset\pi$. More explicitly, complete each connected geometric Galois cover by normalizing $\P^1$ in its function field and take the stabilizer of a point above $s$. Making compatible choices gives $I_s$, well-defined up to conjugation. If $s\in S(\F_Q)$, the action of a lift of Frobenius on $V_{I_s}$ is independent of the lift. For example, if $V$ is the permutation representation associated to a finite étale cover, the inertia orbits are precisely the points on the completed cover over $s$. Thus, $\tr(V_{I_s})$ counts the rational points in this fiber.

We would like to sum the traces over $U(\F_Q)$. In the application to pencils, it will be more convenient to include the contributions of the missing points as well. We will write $R(V)$ for the space accounting for the error in the first sum and $K(V)$ for the kernel obtained by removing the contribution of the missing points, as in \eqref{exact} below. We prove the following proposition in Sections \ref{sec:marked} and \ref{sec:local}.

\begin{prop}\label{prop:raw}
To a representation $V$ on $U$ we can associate finite-dimensional Frobenius spaces $R(V)$ and $K(V)$ such that for all $m\ge 1$,
\begin{equation}\label{raw}
\sum_{x\in U(\F_Q)}\tr(V_x)=Q\tr(V^{\ct})-\tr(R(V)).
\end{equation}
We have an exact sequence
\begin{equation}\label{exact}
0\to K(V)\to R(V)\to\bigoplus_{s\in S}V_{I_s}\to V_\pi\to 0,
\end{equation}
where Frobenius permutes the summands in the direct sum. The constructions are additive in $V$. The eigenvalues on $K(V^\vee)$ are $q/\alpha$ as $\alpha$ ranges over the eigenvalues on $K(V)$ with multiplicity.

Moreover, suppose that we have a family of punctured lines and a representation on the total open. Assume that the base is smooth and integral over a finite field or over the ring of integers of a number field with finitely many primes inverted, and that $\ell$ is invertible on the base. Then, after shrinking the base, $R(V)$, $K(V)$, and all the terms and maps of \eqref{exact} are given by representations and maps on the base, compatibly with passage to fibers. The individual local terms are defined over the incidence parametrizing a line together with a puncture.

Finally, suppose that $V$ is defined on an open subset of $\P^N$ over $\F_q$, where $N\ge 1$. Then, there is a non-empty open subset of the Grassmannian of lines, defined over $\F_q$, with the following property. If two $\F_Q$-lines in this open have a common missing point $s$ rational over $\F_Q$, the two spaces $V_{I_s}$ obtained by restriction to these lines are canonically isomorphic, compatibly with the $Q$-power Frobenius.
\end{prop}

Indeed, taking traces in \eqref{exact} and using \eqref{raw}, we have
\[
\sum_{x\in U(\F_Q)}\tr(V_x)+\sum_{s\in S(\F_Q)}\tr(V_{I_s})
=Q\tr(V^{\ct})+\tr(V_\pi)-\tr(K(V)).
\]
Thus, if $V^{\ct}\to V_\pi$ is an isomorphism, the first two terms on the right-hand side give $(Q+1)\tr(V^{\ct})$, as one would expect for a sum over $\P^1$. The main difficulty is to bound the remaining term. The following is the form of the trace formula we will apply to a pencil.

\begin{thm}\label{thm:line}
Let $V$ be pure of weight $w$ on a non-empty open subset $U$ of $\P^N$, with $N\ge 1$. For a general line $L$ we have, over every finite extension of its field of definition,
\begin{equation}\label{sum}
\sum_{x\in (L\cap U)(\F_Q)}\tr(V_x)+
\sum_{s\in (L-U)(\F_Q)}\tr(V_{I_s})
=(Q+1)\tr(V^{\ct})-\tr(K_L),
\end{equation}
where $K_L=K(V|_{L\cap U})$ is pure of weight $w+1$. At a rational missing point $s$, the eigenvalues on $V_{I_s}$ have absolute value at most $Q^{w/2}$.
\end{thm}

If necessary, we remove an additional hyperplane before constructing $K_L$ so that the line has a puncture. At any extra point removed in this way the inertia action is trivial, so its trace occurs in the second sum instead of the first. Throughout, if $L$ is defined over an extension of $\F_q$, we use $Q$ for the size of a field containing this extension.

\section{Correlation doubling}\label{sec:doubling}

In this section, we prove the following estimate.

\begin{thm}\label{thm:doubling}
Suppose that $V$ is pure of weight $w$ on a non-empty open subset $U$ of $\A^1$. Then, every eigenvalue of Frobenius on $R(V)$ has absolute value at most $q^{(w+1)/2}$.
\end{thm}

Suppose for simplicity that $w=0$ and $V^{\ct}=0$. Then, the trivial bound for the sum in \eqref{raw} is $O(Q)$. The idea is that if there is an eigenvalue of absolute value $q^{1/2+\ep}$ on $R(V)$, we can replace $V$ by another representation of weight zero for which $R(V)$ has an eigenvalue of absolute value at least $q^{1/2+2\ep}$. Iterating, we contradict the trivial bound.

We will only use \eqref{raw} and the assertion that $R(V)$ varies in families. In particular, we will not use duality or the description of the local terms until the proof of Theorem \ref{thm:line} at the end of this section.

\subsection{Representations with real traces.}

We first explain why real traces are useful. Suppose, for example, that $V$ has real traces on an open subset $U$ of $\A^1$. Then,
\[
0\le\sum_{x\in U(\F_Q)}\tr(V_x)^2
=Q\tr((V^{\otimes 2})^{\ct})-\tr(R(V^{\otimes 2})).
\]
By Lemma \ref{lem:powers}(ii), if this sum is not identically zero, then, after cancellation, an eigenvalue of largest absolute value must come from the first term on the right-hand side. In particular, we can bound the sum without knowing anything about the eigenvalues on $R(V^{\otimes 2})$.

\begin{lem}\label{lem:real}
Let $V$ be a representation on a non-empty open subset $U$ of $\A^N$ with real traces over all finite extensions. Then, after a finite extension of coefficients, $V$ has a filtration with pure quotients of strictly decreasing weights.
\end{lem}
\begin{proof}
We may assume that $N>0$, since over a point we can simply group the generalized eigenspaces by absolute value. We first show that the absolute values of the eigenvalues, ordered by size and normalized to the same field, are independent of the point. Here, at a point of degree $h$, we take the $h$th roots of the absolute values of the eigenvalues of $F^h$.

It suffices to prove this for the product of the $j$ largest absolute values for each $j$, i.e. for the largest absolute value on $\bigwedge^j V$. Let $x,y$ be distinct closed points of $U$ and extend the ground field, which we again denote by $\F_q$, so that both points are rational. Write $W=\bigwedge^j V$ and let $M_x$ be the largest absolute value of an eigenvalue on $W_x$, and similarly for $y$. By Newton's identities, the traces of $W$ are real. Thus, for any positive integer $a$ and the line $L$ joining $x$ and $y$, we have
\[
0\le \tr(W_x)^{2a}\le \sum_{z\in (L\cap U)(\F_Q)}\tr(W_z)^{2a}.
\]
Applying \eqref{raw} on $L$ to $W^{\otimes 2a}$ and using the above observation, the right-hand side is $O((qM_y^{2a})^m)$, since the fixed part is a subspace of $W_y^{\otimes 2a}$. On the left, all products of $2a$ eigenvalues occur with positive multiplicity. Hence, by Lemma \ref{lem:powers}, $M_x^{2a}\le qM_y^{2a}$. Taking $2a$th roots, letting $a$ tend to infinity, and interchanging $x$ and $y$ gives equality.

Returning to the original ground field, suppose there is a strict drop after the $j$th absolute value. In the fiber at $z$, let $E_z$ be the sum of the generalized eigenspaces corresponding to the first $j$ eigenvalues. To show that these subspaces give a subrepresentation, it suffices to recover the line $\det E_z$ in $W_z$.

Now, the eigenvalue on $\det E_z$ is simple and is the unique eigenvalue of largest absolute value on $W_z$. In particular, it is real since the characteristic polynomial has real coefficients. Squaring gets rid of the possible sign. Thus, denoting its normalized absolute value by $M$, we obtain
\[
\tr(W_z)^2=M^{2m}+o(M^{2m})
\]
uniformly for $z\in U(\F_Q)$, since the gap between the first two normalized absolute values is independent of $z$. By Lemma \ref{lem:linefixed}, we can choose a line $L$ over some $\F_{q^h}$ preserving the fixed part of $W^{\otimes 2}$. Summing over $L\cap U$ for $h\mid m$ gives
\[
(qM^2)^m+o((qM^2)^m)=Q\tr((W^{\otimes 2})^{\ct})-\tr(R(W^{\otimes 2}|_{L\cap U})).
\]
Again, the leading term has to come from the fixed part. Thus, $M^{2h}$ is an eigenvalue of $F^h$ on $(W^{\otimes 2})^{\ct}$. Its eigenspace is stable under $F$ since $F$ commutes with $F^h$. To identify this space in the fiber at $z$, we can pass to a common extension of $\F_{q^h}$ and the residue field of $z$. The eigenvalue of largest absolute value in this fiber is simple, so the space in question is precisely $(\det E_z)^{\otimes 2}$.

Contracting one factor against $W^\vee$ now gives $\det E_z$, whence
\[
E_z=\{v\in V_z\colon v\wedge\det E_z=0\}.
\]
Both operations commute with transport. Doing this at each strict drop gives the desired filtration, since the resulting subspaces are nested at one point and hence everywhere. A splitting field at one point suffices.
\end{proof}

\subsection{A second moment on the plane.}

The correlations we consider below are parametrized by the affine transformations $x\mapsto ax+b$. We will be able to estimate their second moment over $a$ and $b$. The following lemma explains how to use this to bound individual eigenvalues.

\begin{lem}\label{lem:plane}
Let $Y$ be a representation with real traces over all finite extensions on a non-empty open subset $U$ of $\A^2$. Suppose that
\[
\sum_{(a,b)\in U(\F_Q)}\tr(Y_{a,b})^2\ll Q^{2+w}.
\]
Then, at each point over $\F_Q$, every eigenvalue has absolute value at most $Q^{w/2}$.
\end{lem}
\begin{proof}
Suppose otherwise and let $T$ be the first non-zero step in the filtration of Lemma \ref{lem:real}, of weight $u>w$. Its traces are real since the eigenvalues of largest absolute value are stable under complex conjugation. As $\tr((Y/T)_{a,b})=o(Q^{u/2})$ uniformly, we have
\begin{equation}\label{little}
\sum_{(a,b)\in U(\F_Q)}\tr(T_{a,b})^2=o(Q^{2+u}).
\end{equation}

The idea is to sum first over $b$ and then over $a$. If \eqref{little} holds, then the main term in the first sum has to cancel upon summing over $a$. We will see that this forces it to cancel for each individual $a$ in a non-empty open set.

After a linear change of coordinates and possibly extending the ground field, we may assume that a general line with $a$ fixed preserves the fixed part of $T^{\otimes 2}$. Thus, for $a$ in a non-empty open subset $D$ of $\A^1$, we have
\begin{equation}\label{oneRow}
\sum_{b\colon (a,b)\in U(\F_Q)}\tr(T_{a,b})^2
=Q\tr((T^{\otimes 2})^{\ct})-\tr(J_a),
\end{equation}
where $J_a$ is the space $R$ in \eqref{raw} for $T^{\otimes 2}$ restricted to the line with first coordinate $a$. By Proposition \ref{prop:raw}, these spaces are the fibers of a representation $J$ on $D$. Since the summands are non-negative, \eqref{little} still holds if we restrict to $a\in D$. Applying \eqref{raw} to $J$ and using $\#D=Q+O(1)$ gives
\[
Q^2\tr((T^{\otimes 2})^{\ct})-Q\tr(J^{\ct})+\tr(R(J))=o(Q^{2+u}).
\]

Each eigenvalue in the first term has absolute value $q^{2+u}$ and hence has to cancel by Lemma \ref{lem:powers}(i). Since the second term is the only one with a minus sign, for every eigenvalue $\beta$ on $(T^{\otimes 2})^{\ct}$, the eigenvalue $q\beta$ must occur on $J^{\ct}$ with at least the same multiplicity.

Now, fix any $a\in D$, extending the ground field if necessary. Since $J^{\ct}\subset J_a$, every term in $Q\tr((T^{\otimes 2})^{\ct})$ already cancels against a term of $\tr(J_a)$ in \eqref{oneRow}. Thus, the sum of squares in \eqref{oneRow} is a power sum with only negative coefficients remaining. By Lemma \ref{lem:powers}(ii), it vanishes identically. Taking any closed point on this line in $U$, we see that the traces of all positive powers of Frobenius at this point vanish, which is impossible since $T$ is non-zero.
\end{proof}

\subsection{Correlations with affine translates.}

\begin{proof}[Proof of Theorem \ref{thm:doubling}]
By \eqref{raw} and Lemma \ref{lem:powers}, twisting by a constant character has the effect of twisting $R(V)$ by the same character, as far as the eigenvalues are concerned. Thus, we may assume that $w=0$. In this case, $\tr(R(V))=O(Q)$ by the trivial bound in \eqref{raw}, so all eigenvalues on $R(V)$ have absolute value at most $q$.

Suppose that there is an eigenvalue $\alpha$ on $R(V)$ of absolute value $q^{1/2+\ep}$ with $\ep>0$. We first reduce to the case that $V^{\ct}=0$ and $V$ has real traces. Given a short exact sequence $0\to V'\to V\to V''\to 0$, we have by \eqref{raw}
\begin{equation}\label{seq}
\tr(R(V'))+\tr(R(V''))=\tr(R(V))+
Q\tr(\coker(V^{\ct}\to (V'')^{\ct})).
\end{equation}
In particular, $\alpha$ occurs on $R(V')$ or $R(V'')$ and so we may replace $V$ by a simple constituent. This constituent cannot be constant, since in that case \eqref{raw} gives $\tr(R(V))=(\#S(\F_Q)-1)\tr(V)=O(1)$ for $S=\P^1-U$. By simplicity, neither $V$ nor $V^\vee$ has fixed vectors. Replacing $V$ by $V\oplus V^\vee$ now gives the desired reduction, since in weight zero the trace of the dual is the complex conjugate of the trace.

For $x\in\F_Q$, let $f(x)=\tr(V_x)$ if $x\in U(\F_Q)$ and $f(x)=0$ otherwise. We would like to realize
\[
\tr(R(V))^2=\left(\sum_x f(x)\right)^2=\sum_{x,y}f(x)f(y)
\]
as a sum on a line, since $\alpha^2$ occurs on the left-hand side. To this end, for $a,b\in\F_Q$, let
\[
c(a,b)=-\sum_x f(x)f(ax+b).
\]
Summing over the lines of any fixed slope $a$ gives
\begin{equation}\label{square}
\sum_b c(a,b)=-\tr(R(V))^2.
\end{equation}

The advantage of allowing $a$ to vary is that we can easily bound the variance of $c(a,b)$. Indeed, for $x\ne x'$, the map
\[
(a,b)\mapsto (ax+b,ax'+b)
\]
is a bijection of $\F_Q^2$. Thus, if we choose $a,b$ independently and uniformly at random, the summands defining $c(a,b)$ are pairwise independent, so that
\begin{equation}\label{corr}
\Var_{a,b}(c(a,b))=\sum_x f(x)^2\Var_y(f(y))\ll Q,
\end{equation}
where we used that $|f(x)|\le\dim V$.

Of course, this says nothing a priori about the mean, which by \eqref{square} is $-\tr(R(V))^2/Q$. For instance, if $f$ were identically one, the variance would vanish and the mean would be $-Q$. It is here that we use that $V^{\ct}=0$.

Consider the representation on $U\times U$ with fiber $V_x\otimes V_y$ at $(x,y)$. It has no fixed vectors, as we see already by fixing $y$ and varying $x$. By Lemma \ref{lem:linefixed}, the same holds on a general line $y=ax+b$. Applying Proposition \ref{prop:raw} on these lines, we obtain a representation $A$ on a non-empty open subset of the $(a,b)$-plane such that
\[
\tr(A_{a,b})=c(a,b).
\]
Here, $A_{a,b}$ is the space $R$ in \eqref{raw} for the restriction of the above representation to $y=ax+b$. This explains the minus sign in the definition of $c(a,b)$.

Recall that \eqref{corr} bounds the second moment of $c(a,b)-\E c$ on the whole plane. On the open subset where $A$ is defined, we have
\[
c(a,b)-\E c=\tr(A_{a,b})+\frac{\tr(R(V))^2}{Q}
=\tr\left(A_{a,b}\oplus R(V)^{\otimes 2}(-1)\right).
\]
The point is that subtracting the mean gives a \emph{direct sum}. Multiplying \eqref{corr} by $Q^2$ and restricting the sum to this open subset gives a bound of $O(Q^3)$ for the sum of the squares of the traces of this representation. Thus, by Lemma \ref{lem:plane}, all its eigenvalues have absolute value at most $Q^{1/2}$.

Applying this to the constant summand gives $|\alpha|^2/q\le q^{1/2}$, i.e. $|\alpha|\le q^{3/4}$. To do better, we use the bound for the other summand.

Fix a slope $a$ for which $A$ is defined on a non-empty open subset of the $b$-line, and denote its restriction to this open subset again by $A$. If this requires a field extension of degree $h$, we replace $q$ by $q^h$ and $\alpha$ by $\alpha^h$, which does not change $\ep$. Since we omit $O(1)$ values of $b$, each contributing $O(Q)$ to \eqref{square}, applying \eqref{raw} on this line gives
\[
-\tr(R(V))^2+O(Q)=Q\tr(A^{\ct})-\tr(R(A)).
\]
It follows that $\alpha^2$ occurs on $R(A)$. Indeed, in
\[
\tr(R(A))=\tr(R(V))^2+Q\tr(A^{\ct})+O(Q)
\]
it occurs with positive multiplicity on the right-hand side, and $|\alpha^2|>q$.

Now, $A$ has real traces, so by Lemma \ref{lem:real} it has a filtration with pure quotients, necessarily of weights at most one. By \eqref{seq}, we can replace $A$ by one of these quotients so that $\alpha^2$ still occurs on $R(A)$. Since the weight of $A$ is at most one, twisting $A$ to have weight zero decreases the absolute value of this eigenvalue by at most a factor of $\sqrt q$. Thus, replacing $V$ by this twist of $A$, we have produced an eigenvalue on $R(V)$ of absolute value at least
\[
\frac{|\alpha|^2}{\sqrt q}=q^{1/2+2\ep}.
\]
Iterating, we eventually contradict the trivial bound. Note that we do not need any uniformity in the dimension of the representations in this argument.
\end{proof}

\subsection{Adding the missing points.}

We first record a consequence of Theorem \ref{thm:doubling} which will be used several times in the proof.

\begin{lem}\label{lem:split}
For representations pure of a given weight on a non-empty open subset of $\P^N$, taking geometric invariants is exact. Moreover, for such a representation $V$, the map $V^{\ct}\to V_\pi$ is an isomorphism. In particular, $V^{\ct}$ has a canonical complement in $V$.
\end{lem}
\begin{proof}
By Lemma \ref{lem:linefixed}, we can restrict to an open subset of a general line, the case of a point being immediate. Suppose the three representations in \eqref{seq} are pure of weight $w$. If the cokernel were non-zero, the right-hand side would contain an eigenvalue of absolute value $q^{(w+2)/2}$, whereas on the left-hand side all eigenvalues have absolute value at most $q^{(w+1)/2}$ by Theorem \ref{thm:doubling}. This proves exactness.

Applying exactness to $V^\vee\to (V^{\ct})^\vee$, we see that any linear form on $V^{\ct}$ extends to a geometrically invariant linear form on $V$, which necessarily factors through $V_\pi$. Thus, $V^{\ct}\to V_\pi$ is injective. Applying the same argument to $V^\vee$ gives surjectivity. We take $\ker(V\to V_\pi)$ as the complement.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:line}]
By Lemmas \ref{lem:linefixed} and \ref{lem:split}, taking traces in \eqref{exact} and substituting in \eqref{raw} gives \eqref{sum}. Indeed, only the rational missing points contribute to the trace of the direct sum in \eqref{exact}.

We can assume that the line and the missing point $s$ are defined over $\F_q$ by extending the ground field. By \eqref{exact} and Theorem \ref{thm:doubling}, the eigenvalues on $V_{I_s}$ have absolute value at most $q^{(w+1)/2}$. To remove the extra factor of $\sqrt q$, note that for every $k\ge 1$ we have a surjection
\[
(V^{\otimes k})_{I_s}\twoheadrightarrow (V_{I_s})^{\otimes k}.
\]
Thus, if $\lambda$ is an eigenvalue on $V_{I_s}$, then $|\lambda|^k\le q^{(kw+1)/2}$. Taking $k$th roots and letting $k$ tend to infinity gives the desired bound.

Finally, if $\alpha$ is an eigenvalue on $K_L$, then $q/\alpha$ occurs on the corresponding space for $V^\vee$ by Proposition \ref{prop:raw}. Since $K$ is a subspace of $R$ in both cases, Theorem \ref{thm:doubling} gives
\[
|\alpha|\le q^{(w+1)/2}\quad\text{and}\quad |q/\alpha|\le q^{(1-w)/2}.
\]
Hence, both inequalities are equalities.
\end{proof}

\section{Variation in families}\label{sec:variation}

Suppose that we have a representation on an open subset of the space of hypersurface sections of $X$. We would like to know how much of the representation is fixed as the section varies. We will use two facts about this fixed part. First, if $X$ also varies, then the fixed parts themselves vary in a family. Second, we can detect the fixed part by averaging traces.

\subsection{Taking the fixed part in a family.}

\begin{lem}\label{lem:spread}
Let $S$ be smooth and integral over a finite field or over the ring of integers of a number field with finitely many primes inverted, and suppose that $\ell$ is invertible on $S$. Let $V$ be a representation on a non-empty open subset $P$ of $\A^N_S$. Then, after shrinking $S$, the spaces fixed under geometric monodromy in the fibers of $P\to S$ form a representation on $S$.
\end{lem}
\begin{proof}
Write $V^{\ct}$ for the space of invariants on the geometric generic fiber. The arithmetic fundamental group of the generic fiber acts on $V^{\ct}$ through the absolute Galois group of $k(S)$, since the geometric fundamental group is normal. If $S$ is the spectrum of a finite field, we are done.

Otherwise, $k(S)$ is infinite, so we can choose a rational point of the generic fiber and extend it to a section after shrinking $S$. The fundamental group of the generic fiber surjects onto $\pi_1^{\et}(P)$, since any connected finite étale cover of $P$ is integral and remains so over the generic point of $S$. Thus, $V^{\ct}$ is a subrepresentation on $P$ and agrees with the pullback of its restriction to the section, since this is the case over the generic point. In particular, it is fixed on every geometric fiber.

It remains to show that we can shrink $S$ once so that there are no additional fixed vectors on any geometric fiber. Note that we do not have to control the monodromy modulo $\ell^a$ for every $a$ simultaneously. Indeed, as in Lemma \ref{lem:linefixed}, a single non-zero minor modulo a sufficiently large power $\ell^a$ suffices to give the desired upper bound on the dimension of the fixed space. After a finite extension of $k(S)$, the geometric connected components of the cover of bases modulo $\ell^a$ are defined over this extension. Spread out these components over the normalization of $S$ in the extension. After shrinking, they are disjoint, of the same respective degrees, geometrically connected in each fiber \tagref{0559}, and permuted in the same way by changes of basis. Since the normalization is finite, we can make this shrinking downstairs. Thus, the orbit of a basis in each geometric fiber is the same up to a choice of basis, giving the desired bound.
\end{proof}

\subsection{Detecting variation by averaging.}

Let $V$ be pure of weight $w$ on a non-empty open subset $U$ of $\P^N$ over $\F_q$. For $t$ chosen uniformly at random in $U(\F_Q)$, we claim that
\begin{equation}\label{meanR}
\E_t\tr(V_t)=\tr(V^{\ct})+O(Q^{(w-1)/2}).
\end{equation}
Here and below we take $m$ sufficiently large that the sets over which we average are non-empty.

Indeed, if $N>0$, choose a random line in $\P^N$ and then a random point on it. This gives a uniform point of $\P^N(\F_Q)$. Extend the trace by zero outside $U$. On a general line $L$, by \eqref{sum}, the average is
\[
\tr(V^{\ct})-\frac{\tr(K_L)}{Q+1}
-\frac{1}{Q+1}\sum_{s\in(L-U)(\F_Q)}\tr(V_{I_s}).
\]
Here, the second term is $O(Q^{(w-1)/2})$ since the $K_L$ form a family on an open subset of the Grassmannian and in particular have bounded rank. The third term is $O(Q^{w/2-1})$ by Theorem \ref{thm:line}, since there are only $O(1)$ missing points.

Now, the probability of choosing an exceptional line is $O(1/Q)$, by counting points on a proper closed subset in an affine chart, and the trace is always $O(Q^{w/2})$. Conditioning on the point lying in $U$ also changes the average by $O(Q^{w/2-1})$, proving \eqref{meanR}. For $N=0$ the claim is immediate.

We will need to distinguish between a trace with small average, which by \eqref{meanR} is quite common, and a trace with small average absolute value.

\begin{lem}\label{lem:detect}
Let $f$ be the difference of the traces of two representations pure of weight $w$ on $U$. Suppose that
\[
\E_t|f(t)-\E f|=o(Q^{w/2}).
\]
Then, $f$ agrees with the difference of the traces on the two fixed parts at every point over every finite extension.
\end{lem}
\begin{proof}
By Lemma \ref{lem:split}, we may remove the fixed parts, which does not change $f-\E f$. Then, by \eqref{meanR}, $Q^{-w/2}|f|$ has average tending to zero. Since $Q^{-w/2}|f|$ is bounded, its mean square also tends to zero.

Now, work over $\ol{\Q}_\ell$. For each simple constituent, take the difference of its multiplicities in the two representations. We claim that the sum of the squares of these differences, one for each isomorphism class, is
\begin{equation}\label{normR}
\lim_{M\to\infty}\frac1M\sum_{m=1}^M Q^{-w}\E_t|f(t)|^2,
\end{equation}
where we omit the finitely many $m$ for which $U(\F_Q)$ is empty. Since this limit is zero, each simple constituent occurs with the same multiplicity in the two representations. Thus, their traces agree everywhere.

To prove the claim, we expand the square in \eqref{normR}. For any two constituents $T$ and $T'$, purity gives
\[
Q^{-w}\ol{\tr(T_t)}\tr(T'_t)=\tr(\Hom(T_t,T'_t)).
\]
By \eqref{meanR}, the average of this expression is $\tr(\Hom(T,T')^{\ct})+O(Q^{-1/2})$. The eigenvalues on this fixed space have absolute value one, so averaging over $m$ picks out the multiplicity of the eigenvalue one. A geometrically invariant map fixed by Frobenius intertwines the arithmetic representations. By Schur's lemma, there is no such non-zero map if $T$ and $T'$ are non-isomorphic. If $T=T'$, the scalars contribute one and the complementary subspace of trace zero endomorphisms contributes nothing, again by Schur's lemma. Thus, only pairs of isomorphic constituents contribute, giving \eqref{normR}.
\end{proof}

\subsection{Point counts of random sections.}

We now give the estimates we will use in conjunction with Lemma \ref{lem:detect}. The second moment will suffice to tell us which terms in the point count of a smooth section can vary. We will need the fourth moment to deal with the singular sections.

\begin{lem}\label{lem:moments}
Let $X$ be a projective variety of dimension $d\ge 2$ over $\F_q$. Choose $r=1$ or $2$ homogeneous forms of degree $D\ge 3$ in the ambient projective space independently and uniformly at random over $\F_Q$, allowing the zero form. Let $Z$ be the number of common zeros on $X(\F_Q)$. Then, $\E Z=\#X/Q^r$ and
\begin{equation}\label{randR}
\E(Z-\E Z)^2=(1-Q^{-r})\E Z,\qquad
\E(Z-\E Z)^4\le \E Z+3(\E Z)^2.
\end{equation}
If we condition on the corresponding section or pencil lying in a given non-empty open subset of the parameter space, the mean changes by $O(Q^{(d-r-1)/2})$ and the variance is $O(Q^{d-r})$.
\end{lem}
\begin{proof}
For $x\in X(\F_Q)$ let $I_x$ be the indicator that all $r$ forms vanish at $x$, so that $Z=\sum_x I_x$ and $\E I_x=Q^{-r}$. Note that the $I_x$ are independent in groups of at most four. Indeed, given four distinct points, to find a form vanishing at the first three and non-zero at the fourth, simply take the product of three linear forms and multiply by a suitable form of degree $D-3$. Thus, the evaluation map at the four points is surjective. Compare \cite[Lemma 4.1]{PS} for pairwise independence.

The first equality of \eqref{randR} follows by adding variances. Expanding the fourth power, any term in which a point occurs exactly once has expectation zero. The terms with all four points equal contribute at most $\sum_x\E I_x$, and each of the three possible pairings contributes at most $(\sum_x\E I_x)^2$.

Finally, we are discarding a proportion $O(1/Q)$ of the choices. Since $Z-\E Z$ has mean zero, the change in the mean is bounded, up to a constant, by the contribution of the discarded choices to $\E|Z-\E Z|$. By Cauchy--Schwarz, this is
\[
\ll Q^{-1/2}\left(\E(Z-\E Z)^2\right)^{1/2}\ll Q^{(d-r-1)/2},
\]
where we used that $\#X\ll Q^d$ by finite projection. To bound the conditional variance, we can center at the original mean. Thus, the conditional variance is at most $\E(Z-\E Z)^2$ divided by the proportion of choices retained, giving the desired bound of $O(Q^{d-r})$. Note that the conditional distribution on the open subset is uniform since every point of projective space has equally many representatives and every pencil has equally many ordered bases.
\end{proof}

\section{The pencil argument}\label{sec:pencil}

In this section, we prove the Weil conjectures by induction on the dimension, subject to the trace formula in Proposition \ref{prop:raw}, two computations of ranks, and the comparison with the Betti numbers. As we saw in the introduction, to go from surfaces to threefolds we need to be able to vary the surface. More generally, to construct the middle representation $V_d(X)$, we need the $V_{d-1}(H)$ of the hypersurface sections $H$ of $X$ to form a representation on an open subset of the space of sections. Thus, we prove the following stronger statement.

\begin{prop}\label{prop:induction}
Let $\mc X\to S$ be smooth projective of relative dimension $d$, where $S$ is smooth and integral over a finite field or over the ring of integers of a number field with finitely many primes inverted. Suppose that $\ell$ is invertible on $S$. Then, after possibly shrinking $S$, there are representations $V_i(\mc X)$ on $S$, $0\le i\le 2d$, with the following properties.
\begin{enumerate}
\item $V_0(\mc X)$ is the permutation representation on the geometric connected components of the fibers and, for $0\le i<d$,
\[
V_{2d-i}(\mc X)=V_i(\mc X)(d-i).
\]
\item For any finite field point of $S$, let $X$ be the corresponding fiber and write $V_i(X)$ for the fiber of $V_i(\mc X)$. Then, $V_i(X)$ is pure of weight $i$, we have \eqref{goal} over every finite extension, and
\[
\rho(X)=\sum_{i=0}^{2d}(-1)^i\dim V_i(X)=e(X).
\]
\end{enumerate}
\end{prop}

Note that we can take $S=\Spec\F_q$. For example, suppose that in applying Proposition \ref{prop:induction} to a family of smooth hypersurface sections we have to discard some of the sections. We can still apply the proposition to any one of these sections individually. In particular, we know the alternating sum of the dimensions even for the smooth sections we have discarded. We will use this in determining their contribution to the point count.

We argue by induction on $d$, simultaneously for all $\ell$. We first do the construction for a single $X$ over $\F_q$ and then explain how to do it in families. As before, we write $Q=q^m$ and $\#X=\#X(\F_Q)$. When averaging over an open subset of a parameter space, we use the uniform measure on its $\F_Q$-points, taking $m$ sufficiently large.

In dimension zero, we simply take the permutation representation on the geometric points. Its dimension is the degree, which is also the Euler characteristic. In general, the geometric connected components of the fibers form a finite étale family by Stein factorization \tagref{0BUN}.

For $d=1$, we fix a projective embedding and $D\ge 3$. A general pencil $L$ of hypersurface sections of degree $D$ has empty base locus and gives a finite map $X\to L$ which is generically étale on each component. Indeed, two general forms do not simultaneously vanish anywhere on $X$, and a general member cuts out a reduced divisor, as is clear by prescribing values and first derivatives.

We apply Theorem \ref{thm:line} to the permutation representation on the points of the varying section. On restricting to $L$, the geometric monodromy orbits correspond to the geometric components of $X$. Moreover, since $X$ is the normalization of $L$ in the cover, the inertia orbits at a missing point correspond to the points of $X$ over it. Passing to coinvariants on a permutation representation simply identifies the basis vectors in each orbit. Thus, the left-hand side of \eqref{sum} counts all the points of $X(\F_Q)$, so that
\[
\#X=(1+Q)\tr(V_0(X))-\tr(K_L).
\]
In particular, $\tr(K_L)$ is independent of $L$. By Lemma \ref{lem:detect}, applied on an affine chart of the space of pencils, we may replace $K_L$ by the part $K^{\ct}$ fixed as $L$ varies. In fact, $\dim K_L=\dim K^{\ct}$, as we see by comparing the traces over all extensions of the field of definition of $L$. Taking $V_1(X)=K^{\ct}$ gives the desired point count for all sufficiently large $m$, and hence for all $m$ by Lemma \ref{lem:small}.

Extending the ground field so that all components are defined and comparing with the classical graph formula for curves recalled just before \eqref{graphR} gives $\dim V_1(X)=\sum_C 2g(C)$, where the sum is over the geometric components. This proves the last equality of the proposition by Riemann--Roch.

\subsection{The families of sections and base loci.}
Suppose now that $d\ge 2$. We fix a projective embedding of $X$ and let $\P^N$ parametrize all degree $D$ hypersurfaces in the ambient projective space, where $D\ge 3$. Denote by $H_s$ the section of $X$ corresponding to $s\in\P^N$. For a line $L\subset\P^N$, denote by $B_L$ the base locus of the corresponding pencil, i.e. the intersection of $H_s$ and $H_t$ for any two distinct $s,t\in L$.

By the discriminant we mean the reduced locus of $s\in\P^N$ for which $H_s$ fails to be smooth of dimension $d-1$. In particular, we impose the singularity condition on the restriction of the equation to $X$. We will need the fact that no component of this locus is a hyperplane when we average over pencils containing a given singular member.

\begin{lem}\label{lem:disc}
The geometric irreducible components of the discriminant are non-linear hypersurfaces, one for each geometric component of $X$. A general point on any of them corresponds to a section with a unique geometric singular point. A general line meets the discriminant transversely in its smooth locus and has smooth base locus of dimension $d-2$.
\end{lem}
\begin{proof}
We work over $\ol{\F}_q$. For a fixed $x\in X$, vanishing of a form and its first derivatives on $X$ at $x$ imposes $d+1$ independent linear conditions. Thus, for $x$ varying on one component, the incidence of pairs $(x,s)$ satisfying these conditions is a projective bundle of dimension $N-1$.

Moreover, we can independently prescribe the first jets at two distinct points. Indeed, we can multiply a variable linear form by the square of a linear form vanishing at the second point but not the first, and by a form of degree $D-3$ non-vanishing at the first point. The resulting first jet at the first point is arbitrary, while that at the second is zero. Interchanging the two points, we obtain the claim. Thus, the incidence of a section with two distinct singular points has dimension at most $N-2$. In particular, the general pair $(x,s)$ in the first incidence has $x$ as the only singular point of $H_s$. It follows that its projection to the space of equations is generically finite onto its image and that the images corresponding to distinct components are distinct hypersurfaces. None is linear since it contains the projectivizations of the kernels of first jet evaluation at two distinct points of the corresponding component, and these two kernels together span the space of forms.

A general line avoids any given closed locus of codimension at least two. The lines through a smooth point of a hypersurface tangent to it form a $\P^{N-2}$, so a general line also meets each hypersurface transversely. Finally, for the base locus to be singular at $x$, the two forms have to vanish there and their differentials on $X$ have to be linearly dependent. The first condition imposes two linear equations, and the second imposes $d-1$ further conditions, since a pair of dependent vectors in a $d$-dimensional vector space varies in dimension $d+1$. Allowing $x$ to vary gives the assertion about $B_L$.
\end{proof}

Applying the induction hypothesis to the family of smooth sections, we obtain the $V_i(H)$ on a non-empty open subset $U$ of the complement of the discriminant. Similarly, applying it to the family of smooth base loci, we obtain the $V_i(B)$ on a non-empty open subset of the Grassmannian of lines in $\P^N$. We may take both opens inside affine charts.

We now fix a non-empty open subset of the Grassmannian, defined over $\F_q$, on which the $V_i(B)$ are defined and call the pencils in this open \emph{good}. We take the open small enough that Proposition \ref{prop:raw}, Lemma \ref{lem:linefixed}, and Theorem \ref{thm:line} apply to $V_{d-1}(H)$ and its two summands in Lemma \ref{lem:split}. We also require that each good line $L$ meet the complement of $U$ only at smooth points of its divisorial components, transversely and away from their pairwise intersections. We can impose these last conditions by the argument in the proof of Lemma \ref{lem:disc}.

We now use the variance estimate from Lemma \ref{lem:moments} to determine which terms in the point counts of $H_s$ and $B_L$ can vary.

\begin{lem}\label{lem:middle}
The representations $V_i(H)$ and $V_j(B)$ are geometrically constant for $i\ne d-1$ and $j\ne d-2$, respectively.
\end{lem}
\begin{proof}
By Lemma \ref{lem:split}, we may split off the geometric fixed part of each $V_i(H)$. Suppose that $j>d-1$ is the largest index for which the remaining summand is non-zero. By Lemma \ref{lem:moments}, we have
\[
\E_s\left|\#H_s-\E_t\#H_t\right|\ll Q^{(d-1)/2}=o(Q^{j/2}).
\]
On expanding $\#H_s$, all the fixed traces cancel against their averages and the terms of weight less than $j$ contribute $O(Q^{(j-1)/2})$ pointwise. Thus, the mean absolute deviation of the remaining trace of weight $j$ is $o(Q^{j/2})$. Since this summand has no geometric fixed vectors, Lemma \ref{lem:detect} implies that its trace vanishes identically. In particular, at any one closed point of $U$, the traces of all powers of Frobenius on this summand vanish. This is impossible by Lemma \ref{lem:powers}, since its dimension is positive.

By induction, $V_i(H)$ and $V_{2(d-1)-i}(H)$ differ by a twist. Thus, this also rules out variation in degrees less than $d-1$. The argument for $B_L$ is identical, applying Lemma \ref{lem:moments} to two forms.
\end{proof}

Write
\[
 A_H=\sum_i(-1)^i\tr(V_i(H)^{\ct})\quad\text{and}\quad
 A_B=\sum_i(-1)^i\tr(V_i(B)^{\ct}).
\]
Here, the fixed parts are taken as the equation and the pencil vary, respectively. Let $W$ be the complement of the fixed part of $V_{d-1}(H)$ given by Lemma \ref{lem:split}. By Lemma \ref{lem:middle}, we have
\begin{equation}\label{movesR}
\#H_s=A_H+(-1)^{d-1}\tr(W_s)
\end{equation}
for $s\in U(\F_Q)$. Similarly, $\#B_L-A_B$ is $(-1)^{d-2}$ times the trace of a representation of weight $d-2$ with no geometric fixed vectors.

Recall that in \eqref{count}, we have to subtract $Q$ times the number of points on the base locus. We first compare $QA_B$ with $A_H$ to see which terms will cancel. Averaging \eqref{movesR} and the analogous identity for $B_L$, and applying \eqref{meanR} and Lemma \ref{lem:moments}, we obtain
\[
 A_H=\frac{\#X}{Q}+O(Q^{(d-2)/2})\quad\text{and}\quad
 A_B=\frac{\#X}{Q^2}+O(Q^{(d-3)/2}).
\]
In particular, $A_H-QA_B=o(Q^{d/2})$. We claim that
\begin{equation}\label{AC}
\begin{aligned}
 Q\tr(V_i(B)^{\ct})&=\tr(V_{i+2}(H)^{\ct})&&\text{for }d-2\le i\le 2d-4,\\
 \tr(V_i(B)^{\ct})&=\tr(V_i(H)^{\ct})&&\text{for }0\le i\le d-2.
\end{aligned}
\end{equation}
Indeed, by Lemma \ref{lem:powers}, the terms of weight at least $d$ in $QA_B$ and $A_H$ agree. This is precisely the first equality, since multiplying by $Q$ increases the weight by two. For the second, suppose that $0\le i\le d-2$. By the induction hypothesis, the terms of weight $2(d-1)-i$ in $QA_B$ and $A_H$ are
\[
 (-1)^i Q^{d-1-i}\tr(V_i(B)^{\ct})\quad\text{and}\quad
 (-1)^i Q^{d-1-i}\tr(V_i(H)^{\ct}),
\]
respectively. Since $2(d-1)-i\ge d$, these terms agree as well.

\subsection{Summing over a pencil.}
Fix a good pencil $L$ defined over $\F_Q$. We would like to sum \eqref{movesR} over the $Q+1$ members of $L$. The difficulty is that we only have \eqref{movesR} for $s\in U$. On the other hand, since $W^{\ct}=0$, Theorem \ref{thm:line} gives
\[
 \sum_{s\in (L\cap U)(\F_Q)}\tr(W_s)+\sum_{s\in (L-U)(\F_Q)}\tr(W_{I_s})=-\tr(K_L).
\]
Here, we can take $K_L$ to be the space associated to the entire $V_{d-1}(H)$. Indeed, by additivity and \eqref{sum} over all extensions, a geometrically constant summand contributes zero to $K_L$.

Thus, for $s\in (L-U)(\F_Q)$, it is natural to ask whether \eqref{movesR} continues to hold with $W_s$ replaced by $W_{I_s}$. Denote the error by
\[
 \ep_s=\#H_s-A_H-(-1)^{d-1}\tr(W_{I_s}).
\]
Note that by our choice of the open in the Grassmannian and Proposition \ref{prop:raw}, any two good lines through $s$ give the same value of $\ep_s$. We will only need to define $\ep_s$ for points $s$ lying on at least one good $\F_Q$-line. We will show that all these errors vanish.

Summing over $L$ and applying \eqref{count}, we obtain
\[
 \#X=(Q+1)A_H+(-1)^d\tr(K_L)+\sum_{s\in (L-U)(\F_Q)}\ep_s-Q\#B_L.
\]
Equivalently,
\begin{equation}\label{pencilR}
\#X=(Q+1)A_H-QA_B+
 \underbrace{(-1)^d\tr(K_L)-Q(\#B_L-A_B)}_{\text{weight }d}
 +\sum_{s\in (L-U)(\F_Q)}\ep_s.
\end{equation}
Observe that the two terms under the brace are of the same weight. Indeed, summing $\tr(W_s)$ along a line increases the weight from $d-1$ to $d$, while multiplying the contribution of the base locus by $Q$ increases the weight from $d-2$ to $d$.

In particular, to determine the sum of the two terms under the brace, it suffices by Lemma \ref{lem:detect} to show that their sum varies by $o(Q^{d/2})$ on average. By \eqref{pencilR}, this is a question about the point counts of the members left out of $U$. The following lemma allows us to avoid estimating any one of these point counts individually.

\begin{lem}\label{lem:omitted}
Averaging over the good pencils, we have
\[
 \E_L\sum_{s\in (L-U)(\F_Q)}|\ep_s|\ll Q^{d/2-1/4}.
\]
\end{lem}
\begin{proof}
We first average over all lines. Choosing a line uniformly at random and then a point on it uniformly at random gives the uniform measure on $\P^N(\F_Q)$. For this measure, by \eqref{randR}, we have
\[
 \E_s\left|\#H_s-\frac{\#X}{Q}\right|^4\ll Q^{2(d-1)},
\]
since it suffices to condition on the coefficient vector being non-zero. The probability that $s$ lies outside $U$ is $O(1/Q)$. Thus, by Hölder's inequality,
\begin{align*}
 \E_L\sum_{s\in (L-U)(\F_Q)}\left|\#H_s-\frac{\#X}{Q}\right|
 &\ll (Q+1)Q^{-3/4}\left(\E_s\left|\#H_s-\frac{\#X}{Q}\right|^4\right)^{1/4}\\
 &\ll Q^{d/2-1/4}.
\end{align*}
The same estimate holds on restricting to good lines, since these have density $1-O(1/Q)$ and the summands are non-negative.

There are $O(1)$ points of $L-U$ for each good $L$. Since $|A_H-\#X/Q|\ll Q^{(d-2)/2}$ and $|\tr(W_{I_s})|\ll Q^{(d-1)/2}$ by Theorem \ref{thm:line}, this gives the desired bound.
\end{proof}

Note that applying Cauchy--Schwarz in place of Hölder's inequality would only give $O(Q^{d/2})$, which explains the use of the fourth moment.

Subtracting the average of \eqref{pencilR} over $L$ from \eqref{pencilR} and applying Lemma \ref{lem:omitted}, we see that the mean absolute deviation of the expression under the brace is $O(Q^{d/2-1/4})$. Thus, applying Lemma \ref{lem:detect} to the difference of the two traces after multiplying by $(-1)^d$, we obtain
\begin{equation}\label{fixedK}
 (-1)^d\left(\tr(K_L)-\tr(K^{\ct})\right)=Q(\#B_L-A_B).
\end{equation}
Here, we have used the fact that $\#B_L-A_B$ has no fixed contribution, and $K^{\ct}$ denotes the fixed part of $K$ as the pencil varies. It follows from \eqref{pencilR} that the sum of the $\ep_s$ is independent of the choice of good line $L$.

\subsection{Recovering individual values.}
We now exploit the fact that the last assertion holds for all good lines. The idea is to fix a missing point $s$ on one good line and compare the average over all good lines with the average over the good lines through $s$. The second average always includes $\ep_s$. We will see that on each component the contribution of the other points changes very little, with one possible exception. Indeed, if $s$ belongs to a hyperplane in the complement of $U$, no other point of that hyperplane lies on a good line through $s$.

\begin{lem}\label{lem:averages}
Let $Z\subset\P^N$ be a reduced hypersurface, $N\ge2$, and let the good lines form a non-empty open of the Grassmannian, defined over $\F_q$, consisting of lines meeting $Z$ transversely in its smooth locus. Suppose we are given complex numbers $f(s)$ for the $s\in Z(\F_Q)$ lying on some good $\F_Q$-line, such that
\[
 \sum_{s\in (L\cap Z)(\F_Q)}f(s)
\]
is independent of the good $\F_Q$-line $L$. Then, for $Q$ sufficiently large in terms of $Z$ and the open, $f$ vanishes on the non-linear components and is constant on each hyperplane component, wherever defined.
\end{lem}
\begin{proof}
We may assume that $f$ is defined at some point. Any $s$ under consideration belongs to a unique geometric component, necessarily defined over $\F_Q$. On each hyperplane component defined over $\F_Q$, we subtract the average of the values of $f$ on the points where it is defined. Each good line meets this hyperplane in one rational point, so the line sums are still independent of $L$. Denote the resulting function, extended by zero to all of $Z(\F_Q)$, by $f$ as well, and put $M=\max_s|f(s)|$.

There are $Q^{2N-2}(1+O(1/Q))$ good lines, and through each point $s$ lying on a good line there are $Q^{N-1}(1+O(1/Q))$ good lines. Indeed, the latter form a non-empty open in the $\P^{N-1}$ of directions through $s$, and the degrees of the equations defining the complement are bounded independently of $s$. Since $\#Z\ll Q^{N-1}$, the average of the line sums is
\[
 Q^{1-N}\sum_{t\in Z(\F_Q)}f(t)+O(M/Q).
\]
We now average over the good lines through $s$. Each such line contributes $f(s)$. For any other point $t\in Z(\F_Q)$, there is a unique line through $s$ and $t$. Thus, if this line is good, the probability of picking up $f(t)$ is $Q^{1-N}(1+O(1/Q))$.

If there is a hyperplane component through $s$, we do not pick up any other point of this hyperplane, but its contribution to the unrestricted sum over $t$ is zero by construction. On each of the remaining components, the points $t\ne s$ for which the line through $s$ and $t$ is good form a non-empty open subset. Indeed, any good line through $s$ meets each of these components away from $s$ in at least one geometric point, by transversality and the degree of the component. Thus, we lose at most $O(Q^{N-2})$ points on each of these components. Again, the implied constant is uniform in $s$, since the Plücker coordinates of the line through $s$ and $t$ are linear in the coordinates of $t$.

It follows that the second average is
\[
 f(s)+Q^{1-N}\sum_{t\in Z(\F_Q)}f(t)+O(M/Q).
\]
Equating the two averages and choosing $s$ with $|f(s)|=M$ gives $M\ll M/Q$. Hence, $M=0$ for $Q$ sufficiently large, as desired.
\end{proof}

Applying Lemma \ref{lem:averages} to the union of the divisorial components of $\P^N-U$, with $f(s)=\ep_s$, we obtain $\ep_s=0$ wherever defined on the non-linear components for $Q$ sufficiently large. In particular, by Lemma \ref{lem:disc}, this deals with all the singular members of good pencils. It remains to deal with the hyperplanes in the complement of $U$.

\subsection{The hyperplanes in the complement of \texorpdfstring{$U$}{U}.}
Fix a point $s_0$ on a hyperplane component of $\P^N-U$ lying on a good pencil. We work over the field of definition of the pair consisting of $s_0$ and one such pencil, which we again denote by $\F_q$. The hyperplane is also defined over this field, since $s_0$ belongs to only one geometric component of the complement. For each good line $L$, denote by $s$ its intersection with this hyperplane. Note that $H_s$ is smooth by Lemma \ref{lem:disc} and our choice of good lines.

For $m$ sufficiently large, $\ep_s=\ep_{s_0}$ by Lemma \ref{lem:averages}. Averaging over $L$ gives
\begin{equation}\label{hypav}
 (-1)^d\ep_{s_0}=\E_L\tr(W_{I_s})+(-1)^d\left(\E_L\#H_s-A_H\right).
\end{equation}
We will show that in the power sum on the left-hand side, each coefficient is non-negative, but the sum of the coefficients is at most zero. The reason for multiplying by $(-1)^d$ is that we would like the trace on the right-hand side to occur with a positive sign.

We first claim that
\begin{equation}\label{hypmean}
 \E_L\#H_s=A_H+o(Q^{(d-1)/2}).
\end{equation}
Indeed, consider a uniform coefficient vector subject to the linear condition defining our hyperplane. At any $x\in X(\F_Q)$ the probability that the form vanishes is $1/Q$, unless vanishing at $x$ is precisely this condition. Since forms of degree $D$ separate points, this can happen for at most one $x$. Thus, the expected number of points is $\#X/Q+O(1)$, and removing the zero vector changes this by $O(Q^{d-N})$.

A uniform line not contained in the hyperplane meets it in a uniform point. For this distribution, we have
\[
 \E_L\left|\#H_s-\frac{\#X}{Q}\right|^4\ll Q^{2(d-1)+1}
\]
by conditioning \eqref{randR} on an event of probability $\asymp 1/Q$. Hence, discarding the bad lines, which have probability $O(1/Q)$, changes the mean by at most
\[
 O\big(Q^{-3/4}Q^{(d-1)/2+1/4}\big)=O(Q^{(d-2)/2})
\]
by Hölder's inequality. This proves \eqref{hypmean} since $A_H=\#X/Q+O(Q^{(d-2)/2})$ and $d\ge 2$.

By Theorem \ref{thm:line}, $\tr(W_{I_s})=O(Q^{(d-1)/2})$. Thus, by \eqref{hypav} and \eqref{hypmean}, we have the same bound for $\ep_{s_0}$, and hence
\[
 \#H_{s_0}-A_H=O(Q^{(d-1)/2}).
\]
Since $H_{s_0}$ is smooth, we can apply the induction hypothesis to $H_{s_0}$ itself. In particular, $\#H_{s_0}$ and $A_H$ are power sums satisfying the same symmetry about weight $d-1$. The above bound rules out terms of weight greater than $d-1$ in their difference, so by symmetry there are no terms of weight less than $d-1$ either.

We can now read off the coefficients of weight less than $d-1$ from the identity
\[
 (-1)^d\ep_{s_0}=\tr(W_{I_{s_0}})+(-1)^d\left(\#H_{s_0}-A_H\right).
\]
Indeed, they all come from $\tr(W_{I_{s_0}})$ and hence are non-negative.

To see this for weight $d-1$, we would like to apply \eqref{meanR} to $W_{I_s}$ as $L$ varies. Although $W_{I_s}$ need not be pure, it has a filtration with pure quotients. Indeed, the traces of $V_{d-1}(H)$ are real by uniqueness of power sums applied to the point counts over all extensions, since the different weights have distinct absolute values. The traces of its fixed part are also real, by taking imaginary parts in \eqref{meanR} and comparing power sums. Thus, $W$ has real traces. On a good line, $W$ has no geometric fixed vectors or coinvariants, so \eqref{raw} shows that $R(W)$ has real traces and \eqref{exact} gives a surjection
\[
 R(W)\longrightarrow\bigoplus_{t\in (L-U)(\ol{\F}_q)}W_{I_t}.
\]
As $L$ varies, the point $s$ gives a section of the family of missing points. Thus, we can project onto the summand $W_{I_s}$ in families. Applying Lemma \ref{lem:real} to $R(W)$ on a possibly smaller affine open of the space of pencils and passing the filtration to this quotient gives the assertion. All the resulting quotients have weight at most $d-1$ by Theorem \ref{thm:line}.

Since $\ep_s$ is constant on the hyperplane wherever defined, we can take both averages in \eqref{hypav} over this smaller open. The proof of \eqref{hypmean} applies without change, since we are still discarding only a proportion $O(1/Q)$ of the lines. By \eqref{meanR}, up to an error of $o(Q^{(d-1)/2})$, the first average is the sum of the traces on the geometric fixed parts of the successive quotients of weight $d-1$. By Lemma \ref{lem:powers}, these traces account for precisely the terms of weight $d-1$ in $(-1)^d\ep_{s_0}$. In particular, their coefficients are non-negative as well.

It remains to add up the coefficients. For a power sum, this amounts to evaluating at $m=0$, so that a trace gives the dimension of the space. This sum of coefficients is unchanged by extending the ground field. By induction and constancy of the Euler characteristic in a smooth projective family (see Section \ref{sec:euler}), the sum of the coefficients of $\#H_{s_0}$ is $e(H_{s_0})$, which is the same for all smooth sections of degree $D$. Thus, comparing with a section in $U$ in \eqref{movesR}, we see that the sum of the coefficients of $\#H_{s_0}-A_H$ is $(-1)^{d-1}\dim W$. It follows that the sum of the coefficients of $(-1)^d\ep_{s_0}$ is
\[
 \dim W_{I_{s_0}}-\dim W\le 0.
\]
Since each coefficient is non-negative, this proves $\ep_{s_0}=0$, as desired.

We have now proved that for any good pencil $L$ and any missing point $s$,
\[
 \#H_s=A_H+(-1)^{d-1}\tr(W_{I_s})
\]
over every extension of the field of definition of the pair $(L,s)$. Indeed, for a non-linear component we initially obtained this only over all sufficiently large extensions, which suffices by Lemma \ref{lem:small}. In particular, if $H_s$ is smooth, the same comparison at $m=0$ gives $\dim W_{I_s}=\dim W$, i.e. inertia acts trivially. This applies also to the smooth sections on non-linear components of the complement of $U$.

\subsection{Construction of the representations.}
Substituting \eqref{fixedK} in \eqref{pencilR} now gives
\begin{equation}\label{completeR}
 \#X=(Q+1)A_H-QA_B+(-1)^d\tr(K^{\ct}).
\end{equation}
This holds for all sufficiently large $m$, since we only need one good pencil over $\F_Q$, and hence for every $m$ by Lemma \ref{lem:small}.

Let us see what remains of $(Q+1)A_H-QA_B$ in \eqref{completeR}. In weights less than $d$, the contributions of $QA_H$ and $QA_B$ cancel by the second equality of \eqref{AC}, leaving just the corresponding terms of $A_H$. In weights greater than $d$, the contributions of $A_H$ and $QA_B$ cancel by the first equality, leaving the corresponding terms of $QA_H$. By induction, these are determined by the terms of weight less than $d$.

In weight $d$, both equalities of \eqref{AC} apply, since both include $i=d-2$. In particular, the contributions of $A_H$, $QA_H$, and $QA_B$ in this weight are all equal to
\[
 (-1)^d Q\tr(V_{d-2}(H)^{\ct}).
\]
Thus, in addition to $(-1)^d\tr(K^{\ct})$, one copy of this term remains. We can therefore take
\begin{equation}\label{rec}
\begin{aligned}
 V_i(X)&=V_i(H)^{\ct}&&\text{for }0\le i<d,\\
 V_d(X)&=V_{d-2}(X)(1)\oplus K^{\ct},\\
 V_{2d-i}(X)&=V_i(X)(d-i)&&\text{for }0\le i<d.
\end{aligned}
\end{equation}
Note that the fixed parts in the first and second lines are taken as the section and the pencil vary, respectively. For instance, for a surface we obtain $V_1(X)$ by taking the fixed part of the degree one space of the varying curve. In degree two, besides the contribution from $K^{\ct}$, we get one copy of $Q$ per geometric component of $X$.

To check the assertion about $V_0(X)$, observe that before restricting to $U$, the incidence of pairs $(x,s)$ with $x\in H_s$ is a projective bundle over $X$. Hence, its geometric connected components correspond to those of $X$, and this remains true after restricting to $U$, since each component is irreducible and dominates the parameter space. On the other hand, these components are the geometric monodromy orbits on the components of the varying section, by Stein factorization. Thus, pullback of functions on components gives the required identification.

We now explain how to carry out the construction over $S$. After possibly shrinking $S$, we choose a relative embedding and apply the induction hypothesis to the family of smooth sections and, for $d\ge 2$, to the family of smooth base loci. We fix the open subset $U$ of the space of sections on which the $V_i(H)$ are defined, taking it inside a relative affine chart. Note that we need to make this choice before constructing $K$, since the points we remove from a pencil $L$ are precisely the points of $L-U$.

To construct $K$ as both the pencil and the point of $S$ vary, we choose a coordinate on the universal line over an affine chart of the relative Grassmannian so that the member at $0$ belongs to $U$. Indeed, the function field of the chart is infinite, so we can make this choice over the generic point and then shrink the chart.

We apply the construction of Section \ref{sec:marked} to the entire $V_{d-1}(H)$ on the intersection of the universal line with $U$, taking $0$ as our auxiliary point. By Proposition \ref{prop:raw}, this gives $K$ over an open subset of the chart, compatibly with passage to fibers. In particular, the splitting used to define $W$ is only needed over finite fields. The fixed summand on each such fiber contributes zero to $K$.

After shrinking $S$, all the parameter opens in question are dense in each fiber. Lemma \ref{lem:spread} gives the two fixed parts in \eqref{rec} over $S$, compatibly with passage to the fibers. Over any finite field point of $S$, we keep the fiber of $U$ fixed. Indeed, the argument applies to any such open of the space of sections. To restrict to good pencils, we only have to shrink the open of the Grassmannian. This leaves $K^{\ct}$ unchanged, since the geometric fundamental group of the smaller open surjects onto that of the original open.

In dimension one, we simply omit the base locus and take $V_1(X)=K^{\ct}$ as above. The identification in degree zero is given by pullback on the relative incidence, so it too holds over $S$. Thus, \eqref{rec} gives representations over $S$ satisfying all the assertions of Proposition \ref{prop:induction} except possibly the equality of the alternating dimension with $e(X)$.

\subsection{The alternating dimension.}
In \eqref{goal}, the eigenvalues of a given weight all occur with the same sign, and the weights have distinct absolute values. Consequently, uniqueness of power sums determines the eigenvalues with multiplicities independently of the embedding of $X$, the degree $D$, and the prime $\ell$. In particular, $\rho(X)$ is independent of these choices. To prove $\rho(X)=e(X)$, we may extend the finite field and work on each geometric component separately by additivity. Thus, we may assume that $X$ is geometrically integral.

Let $L$ be a good pencil with base locus $B$ and let $H$ be a member in $U$, extending the ground field if necessary. We have shown that all the errors in \eqref{pencilR} vanish. Thus, before applying \eqref{fixedK}, we have
\[
 \#X=(Q+1)A_H-Q\#B+(-1)^d\tr(K_L).
\]
Recall that by \eqref{movesR}, evaluating $A_H$ at $m=0$ gives $\rho(H)-(-1)^{d-1}\dim W$. Evaluating both sides of the above identity at $m=0$ and rearranging, we obtain
\begin{equation}\label{diffrank}
 (-1)^d\big(\rho(X)-2\rho(H)+\rho(B)\big)=\dim K_L+2\dim W.
\end{equation}
Let $\delta$ denote the number of distinct geometric singular members of a general pencil of degree $D$. Since inertia acts trivially at all missing smooth members, Proposition \ref{prop:rankmod} shows that the right-hand side of \eqref{diffrank} is divisible by $\ell$ whenever $\ell\ne p$ divides $\delta$, taking $L$ sufficiently general. On the other hand, Proposition \ref{prop:euler} gives
\[
 (-1)^d\big(e(X)-2e(H)+e(B)\big)=p^h\delta
\]
for some $h\ge 0$. Subtracting and applying induction to $H$ and $B$, we see that every such $\ell$ divides $\rho(X)-e(X)$. Note that by working modulo $\ell$, we have avoided having to compute the contribution of any one singular member.

We can repeat the construction over the finite field for each $\ell$ and $D$, since up to \eqref{diffrank} we have only used the equality of the two Euler characteristics in smaller dimensions. As $D$ varies, infinitely many distinct primes $\ell\ne p$ occur by Proposition \ref{prop:euler}. Since $\rho(X)-e(X)$ is a fixed integer, it must be zero.

This completes the proof of Proposition \ref{prop:induction}. Together with Proposition \ref{prop:zeta}, it gives the first three assertions of Theorem \ref{thm:main}.

\section{The trace formula for curves}\label{sec:marked}
In this section and the next, we prove Proposition \ref{prop:raw}. Let $U=\P^1-S$ over $\F_q$, where $S$ is non-empty, and let $V$ be a representation on $U$. We first explain the difficulty in deducing \eqref{raw} from the usual point count formula for curves.

Fix a stable lattice $\Lambda$ in $V$ over the ring of integers $\O$ of the coefficient field. To compute $\tr(V_x)$ modulo $\ell^a$, it suffices to know how Frobenius acts on the bases of the fiber of $\Lambda/\ell^a\Lambda$ at $x$. More precisely, write $E_a=(\O/\ell^a)^{\dim V}$. A frame at a geometric point $x$ of $U$ is an isomorphism
\[
y\colon E_a\to\Lambda_x/\ell^a\Lambda_x.
\]
The frames form a finite étale cover of $U$ with a right action of $G_a=\GL(E_a)$ by precomposition. Denote by $Y_a$ the smooth projective completion of this cover. In general, $Y_a$ need not be geometrically connected.

Given $x\in U(\F_Q)$ and a frame $y$ above $x$, there is a unique $g\in G_a$ so that $F^my=yg$. In particular, the trace of $g$ is precisely the reduction of $\tr(V_x)$ modulo $\ell^a$. Thus, it is natural to count the fixed points of
\[
y\mapsto F^m(y)g^{-1}
\]
on $Y_a$, subtract the contribution from the points over $S$, and sum over $g$ with weight $\Tr(g\mid E_a)$. Note that each $x$ is counted once for each choice of a frame above it. Thus, this computation gives us $|G_a|$ times the desired sum modulo $\ell^a$. The issue is that we cannot simply divide by $|G_a|$ since the power of $\ell$ dividing $|G_a|$ can be arbitrarily large.

To address this, we choose an auxiliary non-empty finite set $T$ of geometric points of $U$, stable under Frobenius. For example, we can take the geometric points associated to any closed point of $U$. We will replace the Tate module of the Jacobian of $Y_a$ by a module which also keeps track of the points over $S$ and $T$. The advantage of doing so is that the resulting module is projective over $\Z_\ell[G_a]$, which will allow us to cancel the factor of $|G_a|$ before reducing modulo $\ell^a$.

\subsection{The marked curves.}
For now, let $Y$ be the smooth projective completion of any finite étale $G$-torsor over $U$. We work over $\ol{\F}_q$ and write $S_Y$ and $T_Y$ for the reduced inverse images of $S$ and $T$, respectively. Let $J_Y$ denote the product of the Jacobians of the components of $Y$, and denote the set of these components by $\pi_0(Y)$.

Recall that the $\ell$-power torsion on the Jacobian can be described in terms of line bundles whose tensor power is trivial. We make two modifications to this description. We allow zeros and poles of the trivializing section over $S$ and specify roots of its values over $T$.

More precisely, for $n$ a power of $\ell$, let $P_n(Y)$ be the group of isomorphism classes of $\mu_n$-torsors over $Y-S_Y$ together with a choice of a point in the fiber above each $t\in T_Y$. The group operation is given by tensor product. Equivalently, we take a line bundle $\mc L$ on $Y-S_Y$ together with a nowhere vanishing section of $\mc L^{\otimes n}$ and a choice of an $n$th root of this section at each $t\in T_Y$. Indeed, taking $n$th roots of the section gives the torsor, and conversely the torsor gives the line bundle by the standard character of $\mu_n$.

We can extend $\mc L$ to $Y$, for example by taking the closure of a divisor representing it. Denoting by $D$ the divisor of the resulting rational section of $\mc L^{\otimes n}$, our data amount to
\[
\mc L^{\otimes n}\cong\O_Y(D),\qquad
e_t^{\otimes n}\mapsto 1_D(t)\quad(t\in T_Y),
\]
where $D$ is supported on $S_Y$, $1_D$ is the canonical rational section of $\O_Y(D)$, and $e_t\in\mc L|_t$. Twisting the extension by a divisor supported on $S_Y$ adds $n$ times this divisor to $D$. In particular, the orders of $D$ modulo $n$ are well-defined. For fixed $D$, an isomorphism on $Y-S_Y$ respecting the data extends uniquely to $Y$ since its $n$th power has order zero at each point of $S_Y$.

We recall the following description of the Tate module of the corresponding Picard $1$-motive (see \cite[Proposition 2.9 and Theorem 3.10]{GP}). We include the argument to explain the role of the auxiliary points and the maps we will need in families.

\begin{lem}\label{lem:marks}
There is a filtration of $P_n(Y)$ with successive quotients
\begin{equation}\label{threeR}
\mu_n^{T_Y}/\mu_n^{\pi_0(Y)},\qquad J_Y[n],\qquad
\ker\left((\Z/n)^{S_Y}\to(\Z/n)^{\pi_0(Y)}\right),
\end{equation}
where the first quotient is by the functions constant on each component and the last map sums the orders on each component. In particular, $P(Y)=\varprojlim_n P_n(Y)$ is free over $\Z_\ell$, $P(Y)/nP(Y)=P_n(Y)$, and
\begin{equation}\label{sizeP}
\rk_{\Z_\ell}P(Y)=\sum_i(2g_i-2)+|S_Y|+|T_Y|,
\end{equation}
where the $g_i$ are the genera of the components of $Y$.

Moreover, $P(Y)$ is projective as a right $\Z_\ell[G]$-module, where the right action $R_g$ is given by pullback by $y\mapsto yg^{-1}$.
\end{lem}
\begin{proof}
Since $\deg\mc L^{\otimes n}=n\deg\mc L$ on each component, the orders of $D$ modulo $n$ sum to zero on each component. Conversely, any such choice of orders lifts to a divisor of degree zero on each component by adjusting the coefficient of one point of $S_Y$ on that component by a multiple of $n$. Now, take an $n$th root of $\O_Y(D)$ using the divisibility of $J_Y(\ol{\F}_q)$, and choose lifts at the points of $T_Y$.

If all the orders are zero modulo $n$, we can take $D=0$. Forgetting the lifts then gives an element of $J_Y[n]$, and each such element arises in this way. For the trivial bundle we can take the section to be $1$ since each constant has an $n$th root. The remaining choices are then elements of $\mu_n$ at the points of $T_Y$, up to multiplying all the choices on a given component by the same root of unity. This proves \eqref{threeR}. Each of the three terms is free over $\Z/n$, and the transition maps from $\ell n$ to $n$ given by taking $\ell$th powers are surjective on all three. This gives \eqref{sizeP} and the assertion about reduction.

We now prove projectivity. The point of specifying the lifts above $T$ is that this eliminates all automorphisms of the torsor respecting the lifts, so that we can descend the torsor to any intermediate cover. More precisely, for any subgroup $H$ of $G$, pullback induces an isomorphism
\[
P_n(Y/H)\to P_n(Y)^H.
\]
Indeed, an $H$-invariant isomorphism class gives an isomorphism with each of its translates. Any automorphism is multiplication by a root of unity on each component, and each component meets $T_Y$, so these isomorphisms are unique. Hence, they automatically satisfy the cocycle condition, and the torsor with its chosen lifts descends along the finite étale map away from the punctures.

Suppose now that $H$ is an $\ell$-Sylow subgroup of $G$. Since $\ell\ne p$, the map $Y\to Y/H$ is tamely ramified. Thus, the ramification term in Riemann--Hurwitz, summed over the components, is $|H||S_{Y/H}|-|S_Y|$. Moreover, $|T_Y|=|H||T_{Y/H}|$. Combining with \eqref{sizeP} gives
\[
\rk_{\Z_\ell}P(Y)=|H|\rk_{\Z_\ell}P(Y/H).
\]
To see that $P_\ell(Y)$ is free over $\F_\ell[H]$, choose an $\F_\ell$-linear retraction $b$ onto $P_\ell(Y)^H$. Consider the $H$-equivariant map
\[
P_\ell(Y)\to\operatorname{Map}(H,P_\ell(Y)^H),\qquad
v\mapsto(h\mapsto b(vh)),
\]
where $H$ acts on the argument by left multiplication. Note that the target is a direct sum of copies of the regular representation of $H$. On $H$-invariants, the map simply takes a vector to the corresponding constant function. Hence, the kernel has no non-zero invariant, so it vanishes by orbit counting since $H$ is an $\ell$-group. By the preceding rank calculation and descent, both sides have the same dimension, so the map is an isomorphism.

Lifting an $\F_\ell[H]$-basis gives a $\Z_\ell[H]$-basis of $P(Y)$ since the translates of the lifts give a basis modulo $\ell$ and hence over $\Z_\ell$. Finally, given a surjection from a free $\Z_\ell[G]$-module onto $P(Y)$, we can average an $H$-equivariant splitting over the $[G:H]$ cosets to obtain a $G$-equivariant splitting, since $[G:H]$ is a unit in $\Z_\ell$.
\end{proof}

\subsection{Passing to the frame covers.}
Before returning to the original representation, we explain how to pass from one cover to another. For a free right $\Z_\ell[G]$-module $P$, the map
\[
P_H\to P^H,\qquad [v]\mapsto\sum_{h\in H}vh
\]
is an isomorphism for any $H\subset G$, as is clear on a copy of the regular representation of $H$. Consequently, the same holds for any projective $P$, also after reduction modulo $n$. Applying this to Lemma \ref{lem:marks} and using descent gives the norm
\begin{equation}\label{eq:marknorm}
P(Y)_H\xrightarrow{\sim}P(Y/H),\qquad
\operatorname{pr}^*\operatorname{Nm}(v)=\sum_{h\in H}vh,
\end{equation}
where $\operatorname{pr}\colon Y\to Y/H$ is the quotient map. The norms are transitive, as can be seen by pulling back to the top curve and summing over cosets.

Recall that a point on the frame cover gives an identification of the corresponding fiber of $\Lambda/\ell^a\Lambda$ with $E_a$. To keep track of how this identification changes with the frame, we take the tensor product over the group ring, i.e. we let
\[
M_a=P(Y_a)\otimes_{\Z_\ell[G_a]}E_a.
\]
This is a direct summand of a sum of copies of $E_a$, so is free over the local ring $\O/\ell^a$. Moreover,
\[
M_{a+1}/\ell^a M_{a+1}\cong
P(Y_{a+1})_{\ker(G_{a+1}\to G_a)}
\otimes_{\Z_\ell[G_a]}E_a\cong M_a.
\]
Indeed, the kernel acts trivially on $E_a$, and the quotient of $Y_{a+1}$ by this kernel is $Y_a$, so the second isomorphism follows from \eqref{eq:marknorm}. In particular,
\[
M(V)=\left(\varprojlim_a M_a\right)[1/\ell]
\]
is finite-dimensional, and the $M_a$ are the reductions of a lattice in $M(V)$.

Note that by the same argument, we can replace the frame cover by any finite torsor dominating it, provided we use the corresponding quotient homomorphism on the groups. Also, if the structure group reduces to a subgroup of $G_a$, we can work with the smaller torsor. Indeed, the frame cover is then a disjoint union of translates of this torsor, which are identified upon tensoring over $\Z_\ell[G_a]$.

For example, to compute $M$ for a direct sum with the direct sum lattice, we can choose a frame for each summand separately, i.e. work over the fiber product over $U$ of the two frame covers. On the first summand, the group changing the second frame acts trivially on the coefficients, so that taking the norm simply removes the second cover. Similarly, we can remove the first cover on the second summand. Thus, $M$ commutes with direct sums.

More generally, given a map of lattices, we can use the same fiber product to obtain a map on the corresponding $M_a$. Indeed, in the two frames, the matrix of the map modulo $\ell^a$ is locally constant and hence constant on each connected component over $\ol{\F}_q$. We can therefore apply this matrix to the coefficients separately on each component of the completed fiber product.

To see that this is well-defined, recall that the relation in the tensor product is
\[
vg\otimes e=v\otimes ge.
\]
Suppose first that we change the source frame by $g$. This multiplies the matrix of the map on the right by $g$, which amounts to applying the original matrix to $ge$, as desired. On the other hand, changing the target frame by $g$ multiplies the matrix on the left by $g^{-1}$. By the same relation in the target, this $g^{-1}$ cancels with the $g$ coming from translating the component.

The construction respects Frobenius and commutes with the norms, since after reduction the matrices are pulled back from the lower level. Similarly, given two composable maps, we can work on the fiber product of the three frame covers, where composition is simply matrix multiplication. In particular, we can apply the construction to a map of representations by clearing denominators and then inverting $\ell$. Applying this to the identity map for two choices of lattice in $V$ gives the independence of $M(V)$ from the choice of lattice.

\begin{lem}\label{lem:markedtrace}
For each $m\ge 1$, we have
\begin{equation}\label{Mtrace}
\tr(M(V))=Q\sum_{t\in T(\F_Q)}\tr(V_t)-\sum_{x\in U(\F_Q)}\tr(V_x).
\end{equation}
\end{lem}
\begin{proof}
Fix $a$ and write $Y=Y_a$ and $G=G_a$. We first address the issue of dividing by $|G|$ mentioned at the beginning of the section. Choose a class function $\chi\colon G\to\O$ lifting the trace of $G$ on $E_a$ with $\chi(1)=\dim V$. For any $\Z_\ell[G]$-endomorphism $A$ of $P(Y)$, we claim that the right-hand side of
\begin{equation}\label{ptrace}
\Tr(A\mid M_a)\equiv\frac{1}{|G|}
\sum_{g\in G}\chi(g)\Tr(AR_{g^{-1}}\mid P(Y))\pmod{\ell^a}
\end{equation}
lies in $\O$ and that the congruence holds.

Indeed, by Lemma \ref{lem:marks}, we can extend $A$ by zero on a complement of $P(Y)$ in a free $\Z_\ell[G]$-module. Only the diagonal entries contribute to either trace, so by linearity it suffices to check the assertion for left multiplication by $h\in G$ on a single copy of $\Z_\ell[G]$. After tensoring with $E_a$, we simply get the action of $h$ on $E_a$. On the other hand, $AR_{g^{-1}}$ fixes a basis element $k\in G$ precisely when $g=k^{-1}hk$. Thus, each $k$ contributes $\chi(h)$ to the sum. In particular, the quotient is exactly $\chi(h)$, which gives the desired congruence upon reduction modulo $\ell^a$.

Now, take $A=F^m$ and write $u(y)=F^m(y)g^{-1}$. We use the graph formula for a morphism of a smooth projective connected curve $C$ to itself,
\[
\Tr(u_*\mid T_\ell\Jac(C))=1+\deg u-\Gamma_u\cdot\Delta_C
\]
(see \cite[Proposition 11.2]{JVs} and \cite[Section 12]{AVs}). Here, $u_*$ is induced by pushforward of divisors. The formula in \tagref{03U1} uses $u^*$, which has the same trace since it is adjoint to $u_*$ under the Weil pairing. On each component of $Y$ preserved by $u$, the morphism is the relative $Q$-power Frobenius followed by an isomorphism. In particular, it has degree $Q$, and the action of $F^mR_{g^{-1}}$ on the Jacobian term of \eqref{threeR} agrees with $u_*$ since it takes a divisor class to the class obtained by applying $u$ to each of its points.

Denote the fixed points of $u$ on $S_Y,T_Y$ by $S_Y^u,T_Y^u$, respectively, and let $i_y(u)$ be the order of $u^*z-z$ at a fixed point $y$ with local parameter $z$. This is the intersection multiplicity of the graph with the diagonal at $(y,y)$. Since Frobenius acts on the roots of unity by raising to the $Q$th power, the first and last terms of \eqref{threeR} contribute $Q|T_Y^u|$ and $|S_Y^u|$, respectively, with a correction of $-Q$ and $-1$ for each preserved component. Consequently,
\begin{equation}\label{graphR}
\Tr(F^mR_{g^{-1}}\mid P(Y))=Q|T_Y^u|+|S_Y^u|-\sum_{uy=y}i_y(u).
\end{equation}
Note that this formula also holds for $m=0$ and $g\ne 1$, since a non-identity frame change acts freely away from the punctures.

For $m>0$, all the intersection multiplicities are one since the differential of $u$ vanishes. The terms above $S$ therefore cancel. For a fixed $x\in U(\F_Q)$, each of the $|G|$ frames above $x$ determines a unique $g$ so that $F^my=yg$. All these elements are conjugate, so dividing the sum of their $\chi$-values by $|G|$ gives an element of $\O$ reducing to $\tr(V_x)$ modulo $\ell^a$. The same applies to the term supported on $T$. Substituting in \eqref{ptrace} and letting $a\to\infty$ gives \eqref{Mtrace}.
\end{proof}

\subsection{Removing the auxiliary points.}
Comparing \eqref{Mtrace} with \eqref{raw}, we see that we have an extra term coming from $T$, whereas we would like a term coming from the fixed vectors. To see how these are related, we consider the map obtained by varying the chosen lifts above $T$ in the trivial torsor. We will also need the map recording the orders at the punctures.

\begin{lem}\label{lem:markmaps}
There is a Frobenius-equivariant sequence
\begin{equation}\label{ends}
0\to V^{\ct}(1)\to \bigoplus_{t\in T}V_t(1)
\xrightarrow{\text{values}}M(V)
\xrightarrow{\text{orders}}\bigoplus_{s\in S}V_{I_s}\to V_\pi\to0,
\end{equation}
exact except possibly at $M(V)$, where $\pi$ is the geometric fundamental group of $U$ and Frobenius permutes the summands in each direct sum. The composition of the two indicated maps is zero.
\end{lem}
\begin{proof}
As before, write $Y=Y_a$ and $G=G_a$, and put $n=\ell^a$. By \eqref{threeR}, we have a sequence
\[
0\to\mu_n^{\pi_0(Y)}\to\mu_n^{T_Y}\to P_n(Y)
\to(\Z/n)^{S_Y}\to(\Z/n)^{\pi_0(Y)}\to0
\]
exact except possibly at $P_n(Y)$, where the composition is zero. We tensor over $\Z/n$ with $E_a$, giving the tensor product the right action $(v\otimes e)g=vg\otimes g^{-1}e$.

Recall that $M_a$ is the group of coinvariants of the middle term after tensoring. Taking coinvariants preserves exactness on the right, so this gives the maps we want out of $M_a$. To get the maps into $M_a$, we instead take invariants, which preserves exactness on the left. The reason we can do both is that $P_n(Y)$ is projective.

Indeed, both $P_n(Y)$ and $\mu_n^{T_Y}$ are projective over $(\Z/n)[G]$, the latter since $G$ acts freely over $T$. They remain projective after tensoring with $E_a$, since for the regular representation the change of coordinates $[g]\otimes e\mapsto [g]\otimes ge$ puts the whole action on the first factor. Thus, on each of these two terms, the group sum identifies coinvariants with invariants. Since the group sum commutes with the maps in the sequence, the composition through $M_a$ is still zero.

Let us identify the terms on either side of $M_a$. On the right, taking coinvariants amounts to choosing one representative of each orbit and taking coinvariants by its stabilizer, since
\[
[yg]\otimes e=[y]\otimes ge.
\]
For a point above $s\in S$, the stabilizer is the image of $I_s$. For a component of $Y$, it is the image of $\pi$ in the coordinates given by a frame on the component, since the frames on this component over a given point of $U$ form a single geometric monodromy orbit. This gives the last two terms of \eqref{ends} at the finite level.

On the left, an invariant tuple is determined by its entry at one representative of each orbit, which must be fixed by the stabilizer since $e_{yg}=g^{-1}e_y$. Thus, we obtain the geometric invariants of $\Lambda/\ell^a\Lambda$ in the first term and the fibers over $T$ in the second, both with a twist coming from $\mu_n$. In both calculations, the change of coordinates upon replacing a representative by its translate shows that the identifications respect Frobenius.

Let us check compatibility with the transition maps from level $a+1$ to level $a$. We reduce the coefficients to $E_a$ and raise the roots of unity to the $\ell$th power. On the left, to obtain the entry of an invariant tuple at a component or a point over $T$, we can take the entry at any one of its lifts. Indeed, the kernel of $G_{a+1}\to G_a$ acts transitively on the lifts and trivially on $E_a$.

On the other hand, on the coinvariants of the term corresponding to $T$, the norm adds the entries over each point. To see that these two descriptions agree under the group sum, note that summing over $G_{a+1}$ amounts to first summing over the kernel and then over coset representatives. Since the kernel acts freely above $T$, the first sum counts each lift exactly once. The same computation for the middle term gives precisely the norm in \eqref{eq:marknorm}.

For the orders, consider a point of $Y_a$ over which $Y_{a+1}\to Y_a$ has ramification index $e$. Then, pullback multiplies the order by $e$, while the sum over the kernel in \eqref{eq:marknorm} counts each point above it $e$ times. Cancelling $e$ in $\Z_\ell$ before reduction, we see that the norm again adds the orders over each point with coefficient one. This commutes with summing the orders on each component.

Finally, we pass to inverse limits and invert $\ell$. Exactness at the indicated terms follows by compactness, and the coinvariants have the asserted limits since the submodule of differences in the lattice is finitely generated and hence closed.
\end{proof}

Note that \eqref{ends} is functorial in $V$. Indeed, on the fiber product of the two frame covers the matrix of a map of lattices is constant on each component, so applying it to the coefficients commutes with taking values and orders. The same holds upon taking norms for either projection by the above calculation. In particular, given two lattices in $V$, we can apply this to the identity map in both directions after clearing denominators. Inverting $\ell$ then gives mutually inverse maps of the two sequences.

We now define $R(V)$ to be the cokernel of the values map in \eqref{ends} and $K(V)$ to be the kernel of the induced map
\[
R(V)\to\bigoplus_{s\in S}V_{I_s}.
\]
This proves \eqref{exact}. Only the rational points of $T$ contribute to the trace, so
\[
\tr(M(V))=Q\sum_{t\in T(\F_Q)}\tr(V_t)-Q\tr(V^{\ct})+\tr(R(V)).
\]
Comparing with Lemma \ref{lem:markedtrace} gives \eqref{raw}. Since the maps in \eqref{ends} respect the decomposition of $M$ for a direct sum of coefficients, $R$ and $K$ are additive in $V$.

Finally, let us check that enlarging $T$ has no effect on $R(V)$ or $K(V)$. At the finite level, forgetting the lifts at the additional points gives a surjection onto $P_n(Y)$ for the original choice of $T$. Since the original lifts already rule out any automorphisms on each component, its kernel consists of independent choices of roots of unity at the new points of $T_Y$. By Lemma \ref{lem:marks}, $P_n(Y)$ is projective over $(\Z/n)[G]$. Hence, this surjection splits over the group ring, so the description of the kernel is preserved upon tensoring over the group ring with $E_a$. In other words, the kernel is exactly the image of the additional summands in the values map. Thus, we get the same cokernel, and the orders map on this cokernel is unchanged.

\section{Duality and variation in families}\label{sec:local}

\subsection{Duality.}
We now deduce the duality assertion of Proposition \ref{prop:raw} from the Weil pairing on the Jacobians of the $Y_a$. We will first compare the traces on $M(V)$ and $M(V^\vee)$. The point is to see that the extra terms coming from $S$ and $T$ cancel when we pass to $K(V)$ and $K(V^\vee)$.

\begin{lem}\label{lem:Kdual}
If the eigenvalues of $F$ on $K(V)$ are $\alpha_1,\ldots,\alpha_b$, then the eigenvalues of $F$ on $K(V^\vee)$ are $q/\alpha_1,\ldots,q/\alpha_b$, counted with multiplicity.
\end{lem}
\begin{proof}
Since the non-zero eigenvalues are determined with multiplicities by their power sums, it suffices to show that for all $m\ge 1$,
\[
\tr(K(V))=Q\Tr(F^{-m}\mid K(V^\vee)).
\]

As in Lemma \ref{lem:markedtrace}, fix a frame cover and let $u=F^mR_{g^{-1}}$. The Weil pairing on $T_\ell J_Y$ is preserved by frame changes, and $F^m$ acts on the target of the pairing by $Q$ \cite[Section 16]{AVs}. Thus, the traces of $u$ and $Qu^{-1}$ on $T_\ell J_Y$ agree. On the other hand, each fixed point in $T_Y$ contributes $Q-1$ to the difference of these traces on $P(Y)$, and each fixed point in $S_Y$ contributes $1-Q$, by \eqref{threeR}. The two corrections for each fixed component cancel, giving
\[
\Tr(u\mid P(Y))-Q\Tr(u^{-1}\mid P(Y))
=(Q-1)(|T_Y^u|-|S_Y^u|).
\]

We multiply by $\chi(g)$ as in \eqref{ptrace} and average over $G$. Using dual frames, we can use the same cover for $V^\vee$, with $g$ acting on the dual coordinates by the inverse transpose. Consequently, $\chi(g)$ lifts the trace of $g^{-1}$ on the dual. Replacing $g$ by $g^{-1}$ in the second sum and applying \eqref{ptrace} shows that the left-hand side after averaging is congruent modulo $\ell^a$ to
\[
\tr(M(V))-Q\Tr(F^{-m}\mid M(V^\vee)).
\]
As in the proof of Lemma \ref{lem:markedtrace}, the contribution from $T$ is congruent to
\[
(Q-1)\sum_{t\in T(\F_Q)}\tr(V_t)\pmod{\ell^a}.
\]

Now, fix $s\in S(\F_Q)$ and $y$ above $s$. Let $H$ be the stabilizer of $y$ and choose $\Phi\in G$ so that $F^my=y\Phi$. Then, $\Phi$ normalizes $H$, and the set of $g$ for which $uy=y$ is $H\Phi$. The $|G|/|H|$ choices of $y$ give conjugate cosets. Thus, the contribution from $s$ is the negative of
\begin{equation}\label{eq:puncture}
\frac{Q-1}{|H|}\sum_{h\in H}\chi(h\Phi).
\end{equation}
In particular, we again have to justify dividing by a number which could be divisible by $\ell$.

Let $\lambda_y\colon H\to\ol{\F}_q^\times$ be the action on the tangent line at $y$. Its image is cyclic of order $e$ prime to $p$, and its kernel $H_1$ is a $p$-group. Indeed, if an element acts on a local parameter by $z\mapsto z+cz^i+\cdots$ with $c\ne 0$ and $i>1$, its $d$th iterate has coefficient $dc$ at $z^i$. Also, for $h\in H$,
\[
\lambda_y(\Phi h\Phi^{-1})=\lambda_{y\Phi}(h)
=\lambda_{F^my}(h)=\lambda_y(h)^Q.
\]
Hence, choosing $\tau$ mapping to a generator of the image, we have $\Phi\tau\Phi^{-1}=\tau^Q$ modulo $H_1$.

It follows that the function
\[
i\mapsto \sum_{h\in H_1}\chi(h\tau^i\Phi)
\]
has periods $e$ and $Q-1$. The first period follows from $\tau^e\in H_1$. For the second, observe that conjugating by $\tau$ replaces the coset $H_1\tau^i\Phi$ by $H_1\tau^{i+1-Q}\Phi$, and $\chi$ is a class function. Hence, the average over $e$ consecutive integers is the same as the average over $Q-1$ consecutive integers, as can be seen by averaging over a common multiple. Since $|H|=e|H_1|$, we can therefore rewrite \eqref{eq:puncture} as
\[
\frac{1}{|H_1|}\sum_{i=1}^{Q-1}\sum_{h\in H_1}\chi(h\tau^i\Phi).
\]
In particular, the only remaining denominator is $|H_1|$, which is a unit in $\O$.

We can choose $y,\Phi,\tau$ compatibly as $a$ varies. Indeed, the stabilizers map surjectively onto one another since the fibers of each transition map are orbits of its kernel. This kernel is an $\ell$-group, so the $H_1$ map isomorphically onto one another, being the Sylow $p$-subgroups. A generator of a quotient of a finite cyclic group lifts to a generator, and the choices of $\Phi$ form a coset of the stabilizer. Keeping the same notation in the limit, the contribution in \eqref{eq:puncture} becomes
\[
\sum_{i=1}^{Q-1}\Tr(\tau^i\Phi\mid V^{H_1}),
\]
since averaging over $H_1$ projects onto $V^{H_1}$. Here, the compatible frames identify $H$ with the image of inertia and $\Phi$ acts on inertia invariants and coinvariants by the $Q$-power Frobenius at $s$.

To evaluate this sum, note that on $V^{H_1}$, we have
\[
(\tau-1)(1+\tau+\cdots+\tau^{Q-1})\Phi=(\tau^Q-1)\Phi=\Phi(\tau-1).
\]
Thus, $\tau-1$ intertwines $(1+\tau+\cdots+\tau^{Q-1})\Phi$ with $\Phi$. Since $\tau$ topologically generates the quotient of the inertia image by $H_1$, the kernel of $\tau-1$ is $V^{I_s}$ and its cokernel is $V_{I_s}$. The induced operators on the kernel and cokernel are $Q\Phi$ and $\Phi$, respectively. The trace of the first operator on the quotient by the kernel is the trace of the second on the image. Hence, subtracting traces gives
\[
\sum_{i=1}^{Q-1}\Tr(\tau^i\Phi\mid V^{H_1})
=Q\tr(V^{I_s})-\tr(V_{I_s}).
\]

Summing over $s$ and putting back the minus sign, we obtain
\begin{align*}
\tr(M(V))-Q\Tr(F^{-m}\mid M(V^\vee))
={}&(Q-1)\sum_{t\in T(\F_Q)}\tr(V_t)\\
&+\sum_{s\in S(\F_Q)}\big(\tr(V_{I_s})-Q\tr(V^{I_s})\big).
\end{align*}
On the other hand, by \eqref{ends} and \eqref{exact}, we have
\begin{align*}
\tr(M(V))={}&Q\sum_{t\in T(\F_Q)}\tr(V_t)-Q\tr(V^{\ct})\\
&+\tr(K(V))+\sum_{s\in S(\F_Q)}\tr(V_{I_s})-\tr(V_\pi).
\end{align*}
Similarly, since taking the dual interchanges invariants and coinvariants, we have
\begin{align*}
Q\Tr(F^{-m}\mid M(V^\vee))
={}&\sum_{t\in T(\F_Q)}\tr(V_t)-\tr(V_\pi)+Q\Tr(F^{-m}\mid K(V^\vee))\\
&+Q\sum_{s\in S(\F_Q)}\tr(V^{I_s})-Q\tr(V^{\ct}).
\end{align*}
Subtracting the last two identities and comparing with the first proves the lemma.
\end{proof}

\subsection{Variation in families.}\label{subsec:move}
Suppose now that we have a family of projective lines over a smooth integral base. Let $U$ be an open subset obtained by removing a non-empty finite set of points from each line, and let $V$ be a representation on $U$. We work over a finite field or over an open of the spectrum of a ring of integers on which $\ell$ is invertible. We claim that after shrinking the base, the construction of \eqref{ends} gives representations on the base whose fibers are the representations constructed in Section \ref{sec:marked}. Note that for any fixed $a$, we can spread out the completed frame cover $Y_a$ after shrinking the base and possibly making a purely inseparable base change. The difficulty is to find a single open which works for all $a$.

We can choose the auxiliary points $T$ over the generic point and spread them out. In positive characteristic, we allow ourselves to pull back by a power of Frobenius on the base. After such a change and shrinking, we may assume that the reduced sets of punctures and auxiliary points are finite étale over the base. Indeed, after passing to the perfect closure of the function field, the reduced points are separable, and the finitely many equations defining them descend to a finite stage.

We first consider the frame cover modulo $\ell$. Over the perfect closure of the function field of the base, we normalize the projective line in this cover. This gives a smooth projective curve, finite flat over the line, with the reduced inverse images of $S$ and $T$ finite étale. The curve, the identification with the given cover over $U$, the group action, the marks, and the multiplicities in the pullbacks of the marked divisors are all defined over a finite stage of the perfect closure. Thus, after a further power of Frobenius in positive characteristic and shrinking the base, we obtain the desired family $Y_1$.

We now explain why we do not need to shrink the base any further. Suppose that we have constructed $Y_a$. The kernel of $G_{a+1}\to G_a$ is elementary abelian since
\[
(1+\ell^a A)(1+\ell^a B)\equiv 1+\ell^a(A+B)\pmod{\ell^{a+1}}.
\]
Thus, étale locally, the next cover away from $S_{Y_a}$ is given by adjoining finitely many $\ell$th roots. We only need to see what happens at the points over $S$.

More precisely, consider the strict henselization $R$ of the local ring of $Y_a$ at a geometric point over a puncture, and let $z$ be a relative parameter cutting out the mark. As $R$ is regular local, it is factorial \tagref{0AG0}. In particular, the character line bundle of a $\mu_\ell$-torsor on $\Spec R[1/z]$ is trivial, and the torsor has an equation
\[
w^\ell=uz^j
\]
for $u\in R^\times$. The unit has an $\ell$th root in $R$. Thus, up to an $\ell$th power, all we have to keep track of is the order $j$ modulo $\ell$. This order is a linear form on the character group of the kernel. Thus, by a change of basis, all the equations can be taken to be $w^\ell=1$, with the possible exception of one equation $w^\ell=z$. It follows that the normalization is locally a disjoint union of copies of $\Spec R$ or of $\Spec R[w]/(w^\ell-z)$. Indeed, these charts are normal and give the prescribed cover off the mark. The equations and isomorphisms descend to étale neighborhoods by finite presentation, and normalization commutes with étale base change \tagref{03GV}. In particular, the new curve is smooth over the base with finite étale reduced marks and locally constant multiplicities, as desired.

It remains to show that $P_n(Y_a)$ varies as a finite local system. Fix $a$ and $n$ and write $Y=Y_a$. Étale locally, we can split the components and the marks \tagref{0BUN}. On each component, choose $t_0\in T_Y$ and lift a prescribed collection of orders to a divisor $D$ of degree zero as in Lemma \ref{lem:marks}. Recall that the data to be parametrized are
\[
\mc L^{\otimes n}\cong\O_Y(D),\qquad
e_t^{\otimes n}\mapsto 1_D(t)\quad(t\in T_Y).
\]
Note that $e_{t_0}$ gives a rigidification of $\mc L$, i.e. a choice of basis along $t_0$. Similarly, $1_D(t_0)$ gives a rigidification of $\O_Y(D)$. Thus, choosing the rigidified root is precisely taking the inverse image of $[\O_Y(D)]$ under multiplication by $n$ on the relative Jacobian. This is finite étale of degree $n^{2g}$ on a component of genus $g$, and the rigidified universal line bundle gives the root itself \cite[Theorem 8.1]{JVs}, \cite[Proposition 20.7]{AVs}. The isomorphism respecting the rigidifications is unique since functions on the proper, geometrically connected, smooth curve come from the base, universally. Finally, at each of the other points of $T_Y$, choosing $e_t$ is a finite étale choice of an $n$th root.

These descriptions agree on overlaps. Indeed, replacing $D$ by $D+nB$ tensors $\mc L$ by $\O_Y(B)$ and the chosen bases by the values of $1_B$. Moreover, as in Lemma \ref{lem:marks}, there are no non-trivial automorphisms respecting the lifts. Thus, the identifications are unique. Tensor product adds the divisors, pullback uses the multiplicities at the marks, and taking $\ell$th powers of the root data gives the reduction from $\ell n$ to $n$. The norms are then determined by pullback and the group sum in \eqref{eq:marknorm}. At each level the points above a given mark and the components are finite étale sets with a group action, so the maps of values and orders, including the identifications using stabilizers, are maps of finite local systems.

Note that the étale neighborhoods used to label the points may depend on $a$ and $n$, but the open in the base is independent of both. The same construction gives the individual terms at a puncture on the reduced incidence parametrizing a line together with a puncture.

We can now undo the Frobenius change of parameters. Indeed, both the map on the base and the induced map on the reduced incidence are universal homeomorphisms, since the latter is obtained by base change followed by reduction. Thus, by \tagref{0BQN}, the finite étale covers and all their maps descend in both cases. Note that the incidence itself need only be finite étale over the base after the change of parameters and reduction.

Passing to the inverse limit and inverting $\ell$, we obtain \eqref{ends} on the base and $V_{I_s}$ on the incidence, compatibly with passage to fibers. Taking the cokernel of the values map and the kernel of the induced orders map gives $R(V)$ and $K(V)$.

\subsection{Independence of the line.}
For a representation on an open subset of $\P^N$, we fix the open of the Grassmannian obtained above, which works for all $a$. Given two lines in this open through the same missing point $s$, we would like to identify the inertia orbits on their frame covers.

Indeed, consider the normalization of $\P^N$ in the frame cover at level $a$. The universal line over this open projects smoothly to $\P^N$, since it is open in the projective bundle of lines through a point. Thus, normalization commutes with this pullback \tagref{03GV}.

After the possible Frobenius change on the space of lines, the normalization is the simultaneous completion $Y_a$ constructed above, by normality. This change induces a bijection on geometric points of the normalizations. To see this, on corresponding affine charts let $A$ and $A'$ be the normalizations before and after the $q^h$-power change of parameters. In the total rings of fractions,
\[
(A')^{q^h}\subset A\subset A'.
\]
Indeed, the generic fiber of the frame cover is finite étale, so its algebra remains reduced after the change of parameters. Since we only adjoined $q^h$th roots of the parameters, taking $q^h$th powers maps the new algebra into the old one. This gives the first inclusion by integrality over the original chart. The second follows by normality of $A'$. The induced map of normalizations is therefore integral, surjective, and radicial.

Thus, on either line, the points above $s$ are canonically the points above $s$ in the normalization of $\P^N$, compatibly with changes of level, the action of $G_a$, and Frobenius over any common field of definition. These points are precisely the inertia orbits on frames. As in Lemma \ref{lem:markmaps}, tensoring their permutation module over $(\Z/\ell^a)[G_a]$ with $E_a$, passing to the limit, and inverting $\ell$ gives $V_{I_s}$. In particular, we can apply this argument directly to the summand $W$ in Section \ref{sec:pencil}, taking the intersection of the opens obtained for $W$ and the entire middle representation. This completes the proof of Proposition \ref{prop:raw}.

\subsection{The rank of \texorpdfstring{$K_L$}{K(L)}.}
We return to the notation of Section \ref{sec:pencil}. Recall that we are interested in the combination $\dim K_L+2\dim W$ occurring in \eqref{diffrank}. We will see that, modulo $\ell$, this is a sum of equal contributions from the singular members of the pencil.

\begin{prop}\label{prop:rankmod}
Suppose that $X$ is geometrically integral, and let $\delta$ denote the number of distinct geometric singular members of a general pencil $L$. If $\ell\ne p$ divides $\delta$, then
\[
\dim K_L+2\dim W\equiv 0\pmod\ell.
\]
\end{prop}
\begin{proof}
Let $V=V^{\ct}\oplus W$ be the middle representation of the smooth sections restricted to $L\cap U$. We will compute $\dim M(V)$ modulo $\ell$ by taking $A=1$ in \eqref{ptrace} on the first frame cover $Y=Y_1$. Indeed, $M_1$ is free of rank $\dim M(V)$ over $\O/\ell\O$, so the trace of the identity on $M_1$ is precisely the reduction of the integer we are trying to compute. In particular, for this calculation we only have to work with a single cover. Write $G=G_1$ and fix a lift $\chi$ of the trace on $E_1$ as in Lemma \ref{lem:markedtrace}, independently of the pencil.

To get rid of the term with $g=1$ in \eqref{ptrace}, we subtract the same expression with $\chi$ replaced by the constant function $\dim V$. This amounts to taking the trivial representation of the same dimension on the same cover $Y$. By \eqref{eq:marknorm} and \eqref{sizeP} applied to $Y/G=\P^1$, its contribution is $(|T|+|S|-2)\dim V$. Since each $g\ne 1$ acts freely off $S_Y$, only the punctures contribute to the difference.

Fix a geometric puncture $s$ and a point $y$ above $s$. Recall that $H$ is the stabilizer of $y$ and $H_1$ is the subgroup acting trivially on the tangent line at $y$. For $1\ne g\in H$, the contribution of $y$ in \eqref{graphR} is $1-i_y(g)$ since $g$ and $g^{-1}$ have the same order of contact with the identity. In particular, this is zero unless $g\in H_1$. Thus, counting the $|G|/|H|$ points above $s$, the contribution of $s$ to the difference is
\begin{equation}\label{contact}
c_s=\frac{1}{|H|}\sum_{1\ne g\in H_1}
(i_y(g)-1)(\dim V-\chi(g)).
\end{equation}

We check that each $c_s$ lies in $\O$. Grouping the terms by $H$-conjugacy classes replaces the denominator by the order of the centralizer of $g$ in $H$. Write $g(z)=z+cz^i+\cdots$, where $i=i_y(g)$ and $c\ne 0$. If $h$ commutes with $g$, comparing coefficients of $z^i$ in $gh=hg$ gives $\lambda_y(h)c=\lambda_y(h)^ic$. Thus, the image of the centralizer on the tangent line has order dividing $i-1$, and the kernel is a $p$-group. Hence, each term after grouping lies in $\O$ since $\ell\ne p$.

Combining the above, we have
\[
\dim M(V)-(|T|+|S|-2)\dim V\equiv\sum_{s\in S}c_s\pmod{\ell\O}.
\]
Observe that we can replace $V$ by $W$ on the left-hand side since the contribution of $V^{\ct}$ cancels. Indeed, for constant coefficients the geometric frame cover is trivial, so \eqref{sizeP} gives the assertion. Moreover, the middle homology in \eqref{ends} vanishes for constant coefficients since the Jacobian of $\P^1$ is trivial. In particular, $K_L=K(W)$. As both $W^{\ct}$ and $W_\pi$ vanish, \eqref{ends} gives
\[
\dim M(W)=|T|\dim W+\dim K_L+\sum_{s\in S}\dim W_{I_s}.
\]
Substituting in the above congruence and rearranging, we obtain
\begin{equation}\label{localrank}
\dim K_L+2\dim W\equiv
\sum_{s\in S}(\dim W-\dim W_{I_s}+c_s)\pmod{\ell\O}.
\end{equation}

At a smooth member omitted from the open, inertia acts trivially on $W$ by Section \ref{sec:pencil} and hence on all of $V$. Thus, $W_{I_s}=W$ and the stabilizer on the frame cover is trivial, so that $c_s=0$ as well. It remains to check that the summands at the singular members are all equal. For this, consider the incidence parametrizing a general pencil together with a singular member. This is geometrically irreducible by Lemma \ref{lem:disc}, since it is open in the bundle of lines through a point of the irreducible reduced discriminant.

By the family construction above, $\dim W_{I_s}$ is constant on a dense open of this incidence. The same holds for $c_s$. Indeed, on the first frame cover we can label the points over the marked member étale locally, so their stabilizers are locally constant. For each non-identity element $g$ of a stabilizer, the order of contact is constant on a dense open. Indeed, the first non-zero coefficient of $g(z)-z$ at the generic point remains non-zero after shrinking. There are only finitely many such conditions. Relabeling the points conjugates the groups and leaves \eqref{contact} unchanged. The possible Frobenius change of parameters preserves the underlying topological space.

Finally, the incidence is finite over the open of transverse pencils, so a general pencil avoids the image of the excluded locus. Thus, the sum in \eqref{localrank} consists of $\delta$ equal terms, apart from the zero terms at smooth members. This proves the proposition since $\ell\O\cap\Z=\ell\Z$.
\end{proof}

\section{Euler characteristics and singular members}\label{sec:euler}

Recall that for a smooth projective variety $X$ we set
\[
e(X)=\sum_{i=0}^{\dim X}(-1)^i\chi(X,\Omega_X^i),
\]
where $\chi$ denotes the coherent Euler characteristic. Note that $e(X)$ is constant in a connected smooth projective family, since each of the sheaves of relative differentials is flat over the base. In particular, all the smooth sections of $X$ of a given degree have the same Euler characteristic.

In view of \eqref{diffrank} and Proposition \ref{prop:rankmod}, we would like to relate $e(X)-2e(H)+e(B)$ to the number of singular members of a general pencil with smooth member $H$ and base locus $B$. For example, in the case of a pencil of plane curves of degree $D$, we have
\[
e(\P^2)-2e(H)+e(B)=3-2(2-(D-1)(D-2))+D^2=3(D-1)^2.
\]
This is precisely the number of singular members counted with multiplicity. On the other hand, in computing the rank in Proposition \ref{prop:rankmod}, we counted each singular member only once. Thus, we need to determine the multiplicity with which each of these members occurs.

\begin{prop}\label{prop:euler}
Let $X$ be a smooth projective geometrically integral variety of dimension $d\ge 2$ over a field of characteristic $p>0$, and fix a projective embedding of $X$. Let $\delta$ be the number of singular members over the algebraic closure of a general pencil of sections of degree $D\ge 3$. Then, for some $h\ge 0$, we have
\[
(-1)^d(e(X)-2e(H)+e(B))=p^h\delta.
\]
Moreover, the left-hand side is a polynomial in $D$ of degree $d$ with leading coefficient $(d+1)\deg X$. In particular, as $D$ varies, infinitely many primes different from $p$ divide some $\delta$.
\end{prop}
\begin{proof}
We work over the algebraic closure. To count the singular members of the pencil, we consider pairs consisting of a member and a singular point on it. Locally, if $g$ is an equation for the member, we are imposing the vanishing of $g$ and its $d$ partial derivatives with respect to local coordinates on $X$. In other words, the scheme $Z$ of such pairs is the zero scheme of the first jet of the universal member in the $X$ direction. This is a section of $J^1\O_X(D)\boxtimes\O_{\P^1}(1)$ on $X\times\P^1$, where the bundle of first jets fits into an exact sequence
\[
0\to\Omega_X^1(D)\to J^1\O_X(D)\to\O_X(D)\to0.
\]

Recall that in Lemma \ref{lem:disc} we worked in the projective space $\P^N$ of degree $D$ equations in the ambient projective space. The incidence of an equation and a singular point of its restriction to $X$ is a projective bundle over $X$ and maps generically one-to-one on geometric points onto the reduced discriminant. Consequently, the extension of function fields is purely inseparable, say of degree $p^h$, and the map is finite flat of degree $p^h$ over a dense open of the discriminant. A general line meets the discriminant transversely in this open. Pulling back to this line gives precisely $Z$, so $\len Z=p^h\delta$.

We would like to compute $\len Z$ using the Koszul resolution of $\O_Z$. To see how to twist this resolution, let us first compute $e(X)-e(H)$. Taking exterior powers of the conormal sequence for $H$ and twisting, we have
\[
0\to\Omega_H^{j-1}(t-D)\to\Omega_X^j(t)|_H\to\Omega_H^j(t)\to0,
\]
where we take forms in degrees outside the usual range to be zero. Applying this successively to the term on the left, we obtain
\[
\chi(H,\Omega_H^j(t))=\sum_{i=0}^j(-1)^{j-i}\chi(H,\Omega_X^i(t-(j-i)D)|_H).
\]
Now, set $t=0$, multiply by $(-1)^j$, and sum over $0\le j\le d-1$. For a given $i$, the twists on the right-hand side are $0,-D,\ldots,-(d-1-i)D$, all with the same sign. Hence, by the ideal sequence of $H$, the sum telescopes. Indeed,
\[
\chi(H,\Omega_X^i(t)|_H)=\chi(X,\Omega_X^i(t))-\chi(X,\Omega_X^i(t-D)).
\]
Subtracting the resulting expression for $e(H)$ from $e(X)$, we get
\[
e(X)-e(H)=\sum_{i=0}^d(-1)^i\chi(X,\Omega_X^i((i-d)D)).
\]

Since $B$ is itself a section of $H$ of degree $D$, the same calculation gives
\begin{align*}
e(H)-e(B)&=\sum_{j=0}^{d-1}(-1)^j\chi(H,\Omega_H^j((j-d+1)D))\\
&=\sum_{i=0}^{d-1}(-1)^i(d-i)\chi(H,\Omega_X^i((i-d+1)D)|_H).
\end{align*}
Here, in the second equality, we used the above formula for $\chi(H,\Omega_H^j(t))$ with $t=(j-d+1)D$. Note that the twist $t-(j-i)D$ is now independent of $j$, so that we get the same term $d-i$ times.

We now subtract $e(H)-e(B)$ from $e(X)-e(H)$, using the ideal sequence once more. For a given twist $(i-d)D$, we get one copy of $\Omega_X^i$ from $e(X)-e(H)$ and $d-i$ further copies from the second sum. The terms with $\Omega_X^{i-1}$ and the same twist occur $d+1-i$ times, with the same sign. Thus,
\begin{equation}\label{eq:doublecut}
\begin{aligned}
&e(X)-2e(H)+e(B)\\
&\qquad=\sum_{i=0}^d(-1)^i(d+1-i)\chi\big(X,(\Omega_X^i\oplus\Omega_X^{i-1})((i-d)D)\big).
\end{aligned}
\end{equation}

We now return to $Z$. At each point of $Z$, the $d+1$ equations cutting out $Z$ form a system of parameters in the regular local ring of $X\times\P^1$, since $Z$ is finite. Thus, they form a regular sequence \tagref{02JN}, so that the Koszul complex resolves $\O_Z$ even when $Z$ is non-reduced. Moreover, twisting by a line bundle does not change the length of $\O_Z$ and hence does not change its Euler characteristic. In view of \eqref{eq:doublecut}, we would like to replace the exterior powers of $T_X$ by sheaves of differentials and have the factor $d+1-i$ come from $\P^1$. For this reason, we twist by
\[
\omega_X(D)\boxtimes\O_{\P^1}(-1).
\]
Indeed, by the exact sequence for the bundle of first jets and the isomorphism $\omega_X\otimes\bigwedge^k T_X\cong\Omega_X^{d-k}$, the $k$th term of the twisted complex has the same Euler characteristic as
\[
(\Omega_X^{d-k}\oplus\Omega_X^{d+1-k})((1-k)D)\boxtimes\O_{\P^1}(-k-1).
\]
Since $\chi(\P^1,\O_{\P^1}(-k-1))=-k$, the term for $k=0$ contributes nothing. Setting $k=d+1-i$ in the remaining terms and comparing with \eqref{eq:doublecut}, we see that
\[
p^h\delta=\len Z=(-1)^d(e(X)-2e(H)+e(B)).
\]

By polynomiality of the Euler characteristic \tagref{089X}, this is a polynomial in $D$ of degree at most $d$. The two sheaves of differentials in the $k$th term have total rank $\binom{d+1}{k}$ and are twisted by $(1-k)D$. Consequently, the coefficient of $D^d$ is
\[
\frac{\deg X}{d!}\sum_{k=1}^{d+1}(-1)^{k+1}k\binom{d+1}{k}(1-k)^d=(d+1)\deg X,
\]
where the equality follows from $k\binom{d+1}{k}=(d+1)\binom{d}{k-1}$ and taking the $d$th finite difference of $x^d$.

Finally, clearing denominators, we obtain a polynomial $f\in\Z[t]$ with $f(3)>0$. Let $N$ be the product of any finite set of primes containing $p$ and the primes dividing the common denominator. Then
\[
\frac{f(3+jNf(3))}{f(3)}
\]
is an integer congruent to $1$ modulo $N$ and is unbounded as $j$ tends to infinity. Thus, some prime outside our set divides a value of $f$, and hence also the corresponding $\delta$.
\end{proof}

\section{Comparison with the Betti numbers}\label{sec:complex}

We now prove the last assertion of Theorem \ref{thm:main}. We already know that $\rho(X)=e(X)$ over finite fields. It follows that the alternating sum of the dimensions of the $V_i(X)$ agrees with the topological Euler characteristic. To see that the dimensions agree individually, we will have to understand what the construction of $K_L$ in Section \ref{sec:marked} gives over $\C$.

\begin{lem}\label{lem:topchern}
Let $X$ be smooth and projective of pure dimension $d$. Then
\[
e(X)=\deg c_d(T_X)=\deg([\Delta]\cdot[\Delta]),
\]
where $\Delta\subset X\times X$ is the diagonal. If $X$ is defined over $\C$, this agrees with the topological Euler characteristic of $X(\C)$.
\end{lem}
\begin{proof}
We may work over the algebraic closure. If $T_X$ has a section with isolated zeros, its Koszul complex gives the first equality directly. In general, for $a$ sufficiently large, $T_X(a)$ is globally generated. Vanishing at a given point imposes $d$ independent conditions on a section, so a general section has a finite, possibly empty, zero scheme. By the formula for the class of the zero scheme \cite[Chapter 14]{F} and the Koszul resolution, we have
\[
\deg c_d(T_X(a))=\sum_{i=0}^d(-1)^i\chi(X,\Omega_X^i(-ia)).
\]
Both sides are polynomial in $a$, so we may set $a=0$. The second equality follows since the normal bundle of $\Delta$ is $T_X$.

Over $\C$ the zeros of the general section above are simple by generic smoothness, so their number also computes the topological Euler number of $T_X(a)$. Again this is polynomial in $a$ by the formula for the Chern classes of a twist. Setting $a=0$ gives the desired result by \cite[Corollary 11.12 and Chapter 14]{MS}.
\end{proof}

Fix a number field and an embedding into $\C$. We work over a non-empty open subset of the spectrum of its ring of integers on which $\ell$ is invertible. We write $H^i(X)$ for the singular cohomology of $X(\C)$ with $\Q_\ell$ coefficients and $b_i(X)$ for its dimension. We may extend coefficients throughout, and we use the compatible roots $\exp(2\pi\sqrt{-1}/\ell^a)$ to trivialize twists over $\C$.

Recall that to construct $V_{d-1}(X)$ we took the part of $V_{d-1}(H)$ fixed as the section $H$ varies. Thus, even if we are interested in the Betti numbers of just one variety, to argue by induction we will have to make the comparison in families.

\begin{prop}\label{prop:comparison}
Let $X$ vary in a smooth projective family of relative dimension $d$ over a smooth integral base as above. Then, we can choose the opens in the construction of Section \ref{sec:pencil} so that, after shrinking the base, we have isomorphisms of local systems on its complex points
\[
V_i(X)\cong H^i(X)\qquad (0\le i\le d).
\]
In particular, $\dim V_i(X)=b_i(X)$ for all $i$.
\end{prop}
\begin{proof}
We proceed by induction on $d$. For $d=0$, both sides are the permutation representation on the geometric points. Suppose now that $d\ge 1$. We carry out the construction in \eqref{rec} over the given base, choosing the opens parametrizing sections and, for $d\ge 2$, base loci so that the induction hypothesis applies to the corresponding families. As in Section \ref{sec:pencil}, we make these choices before constructing $K_L$.

By Lemma \ref{lem:spread}, after shrinking the base, taking each of the fixed spaces in \eqref{rec} commutes with passing to a geometric fiber. For $d\ge 2$, we apply the same lemma to $V_{d-2}(B)$ and its dual as the pencil varies. Note that on a complex fiber we can compute the fixed spaces using ordinary loops. Indeed, a connected finite étale cover of a smooth complex variety remains connected in the analytic topology, so that the monodromy images agree at each finite level.

Note that even after shrinking, we can always find a point of the base with finite residue field. Indeed, by smoothness, the image of the base in the spectrum of the ring of integers is open, so we can simply take a closed point of a non-empty fiber over a finite prime.

Thus, to check an identity between the ranks of these local systems, it suffices to check it on one such fiber. We will use this observation several times, e.g. for the identities obtained from \eqref{AC} and \eqref{fixedK} by evaluating the corresponding power sums at $m=0$. Since $\rho(X)=e(X)$ on the finite fiber and $e(X)$ is constant in the family, it follows from Lemma \ref{lem:topchern} that
\begin{equation}\label{eq:alternating}
\sum_{i=0}^{2d}(-1)^i\dim V_i(X)=\sum_{i=0}^{2d}(-1)^i b_i(X).
\end{equation}

\subsection{Reduction to an upper bound for \texorpdfstring{$\dim K_L$}{dim K(L)}.}
Let $H$ be a general section of $X$. Applying weak Lefschetz \cite[Corollary 7.3]{M} to the degree $D$ Veronese embedding and passing to cohomology with $\Q_\ell$ coefficients, we see that the restriction map $H^j(X)\to H^j(H)$ is an isomorphism for $j<d-1$ and injective for $j=d-1$. Its image is fixed as $H$ varies. Thus, by induction applied to the family of sections and \eqref{rec}, we obtain the desired isomorphisms for $j<d-1$, as well as an injection
\[
H^{d-1}(X)\hookrightarrow V_{d-1}(X).
\]
By \eqref{rec} and Poincaré duality, the dimensions also agree in degrees $>d+1$, and the differences in degrees $d-1$ and $d+1$ are equal. Hence, \eqref{eq:alternating} gives
\begin{equation}\label{eq:middlecomparison}
\dim V_d(X)-b_d(X)=2(\dim V_{d-1}(X)-b_{d-1}(X))\ge 0.
\end{equation}

In particular, it suffices to show that $\dim V_d(X)\le b_d(X)$. We write this inequality in terms of $K_L$, where $L$ is a general pencil with base locus $B$. For $d\ge 2$, it follows from \eqref{fixedK} that $\dim K_L-\dim K^{\ct}$ is the dimension of the moving part of $V_{d-2}(B)$. By \eqref{AC}, the fixed part has dimension $\dim V_{d-2}(X)=b_{d-2}(X)$. Thus, applying induction to $B$, we obtain
\[
\dim K_L-\dim K^{\ct}=b_{d-2}(B)-b_{d-2}(X).
\]
On the other hand, by \eqref{rec}, we have to add $b_{d-2}(X)$ to $\dim K^{\ct}$ to obtain $\dim V_d(X)$. Hence,
\[
\dim V_d(X)=\dim K_L+2b_{d-2}(X)-b_{d-2}(B).
\]
For $d=1$, the same formula holds if we take $B$ to be empty and cohomology in negative degrees to be zero, since $\dim K_L=\dim K^{\ct}$ by the curve case of Section \ref{sec:pencil}. Thus, the estimate we need is
\begin{equation}\label{eq:Kupper}
\dim K_L\le b_d(X)+b_{d-2}(B)-2b_{d-2}(X).
\end{equation}

\subsection{The marked covers over \texorpdfstring{$\C$}{C}.}
We identify $L$ with $\P^1$ and write $U=\P^1-S$ for its intersection with the open subset of the space of sections chosen above. In particular, $S$ may include smooth members of the pencil. Recall that in Section \ref{sec:pencil} we chose $0$ to lie in $U$ and took $T=\{0\}$. We denote the corresponding section by $H$. Since we used the entire middle space of the varying section to construct $K_L$, by induction the local system $V$ on $U$ has fiber $H^{d-1}(H)$ at $0$, and similarly at every other point of $U$.

We claim that $K_L$ consists precisely of those classes in $H^1(U,V)$ which become trivial on a small circle $C_s$ around each $s\in S$, i.e.
\begin{equation}\label{eq:circlekernel}
K_L\cong\ker\left(H^1(U,V)\to\bigoplus_{s\in S}H^1(C_s,V)\right).
\end{equation}

To see this, let $n=\ell^a$ and let $Y$ be the completed cover of frames modulo $n$. We retract $U$ onto a bouquet of $|S|-1$ circles with vertex $0$. The inverse image of this bouquet in $Y-S_Y$ is a graph whose vertices are precisely the points of $T_Y$.

The reason for marking the points above $0$ is that we can then associate to a torsor a value in $\Z/n$ on each edge of this graph. Indeed, given a marked $\mu_n$-torsor on $Y-S_Y$, we orient each edge and lift it to the torsor starting at the prescribed lift of its initial vertex. The endpoint differs from the prescribed lift of the terminal vertex by an $n$th root of unity. Taking its exponent gives a map
\[
P_n(Y)\to H^1(Y-S_Y,T_Y\,;\Z/n).
\]
Indeed, since every vertex is marked, the relative cochain group in degree zero vanishes, so the group on the right is simply one copy of $\Z/n$ per edge, with one orientation chosen on each edge.

If all the exponents vanish, the lifts give a section of the torsor on the graph, and hence on $Y-S_Y$. This section is algebraic, since it picks out connected components of degree one and the algebraic and analytic connected components agree. Thus, the map is injective. To see that it is also surjective, note that by Riemann--Hurwitz, summing over the components of $Y$, we have
\[
\sum_i(2g_i-2)=(|S|-2)\deg(Y/\P^1)-|S_Y|.
\]
Since $|T_Y|=\deg(Y/\P^1)$, it follows from \eqref{sizeP} that $P_n(Y)$ is free of rank $(|S|-1)\deg(Y/\P^1)$ over $\Z/n$, which is precisely the number of edges.

We next explain what happens when we tensor over the frame group as in Section \ref{sec:marked}. Fix an oriented edge downstairs. Its lifts are indexed by the frames $y$ at $0$, and we denote by $c_y$ the exponent on the lift starting at $y$. Recalling that $y$ identifies $E_a$ with the fiber of the lattice at $0$ modulo $n$, we have a map
\[
(c_y)_y\otimes v\mapsto\sum_y c_y y(v),\qquad v\in E_a.
\]
This is well-defined by change of frame. Moreover, it is an isomorphism onto the fiber modulo $n$, since the frames form a single free orbit. Thus, we now have one value in this fiber for each edge downstairs. Note that to obtain the value on a composite path, we have to transport the second value back along the first path before adding it to the first value. This is precisely the rule for cochains with local coefficients. In particular, the identification is independent of the choice of generators of the bouquet.

It remains to describe the two maps at $M(V)$ in \eqref{ends}.
\begin{enumerate}
\item The first map comes from changing the prescribed lifts at the vertices. Multiplying a lift by a root of unity adds its exponent on every edge starting at that vertex and subtracts it on every edge ending there. Applying the above formula to the changes at the vertices gives a single vector in the fiber at $0$. Thus, on each edge downstairs we get this vector minus its transport back along the edge. Since we can obtain any vector by using just one frame, this gives precisely the coboundaries, up to sign.
\item The second map records the orders at the points above $S$. To see how to read these off from the exponents, we join $0$ to $C_s$ by a path, go once around $C_s$ in the positive direction, and return along the same path. We group the frames into orbits under transport around this loop. Each orbit corresponds to going once around a point above $s$. The sum of the exponents in this orbit is the order there modulo $n$. Indeed, locally taking an $n$th root of $z^k$ times a unit gives the multiplier $\exp(2\pi\sqrt{-1}k/n)$ around $z=0$. In the coinvariants under transport around $C_s$, all the frames in an orbit give the same value on $v$. Thus, the above formula adds the exponents in each orbit, and we obtain precisely the restriction to $C_s$, since $H^1$ of a circle with local coefficients is the space of coinvariants.
\end{enumerate}
Finally, the norm maps add the exponents over the lifts of an edge. Indeed, pulling back the norm gives the group sum, and all the edges lie in the unramified open. Raising the roots of unity to the $\ell$th power simply reduces the exponents. Thus, passing to the limit and inverting $\ell$, we obtain
\[
V|_0\to H^1(U,\{0\}\,;V)\to\bigoplus_{s\in S}H^1(C_s,V).
\]
The image of the first map consists of the coboundaries. Thus, taking the quotient gives $H^1(U,V)$ in the middle, proving \eqref{eq:circlekernel}.

\subsection{The upper bound.}
Let $p\colon Z\to X$ be the blowup along $B$, with the resulting map $f\colon Z\to\P^1$. For $d=1$, we take $Z=X$. We identify $H$ with the fiber above $0$ and write $Z_U=f^{-1}(U)$. We first show that each class in $K_L$ comes from a class on $Z$ which restricts to zero on $H$, i.e.
\begin{equation}\label{eq:Kimage}
K_L\subseteq\im\left(\ker(H^d(Z)\to H^d(H))\to H^d(Z_U)\right).
\end{equation}

Indeed, $Z_U\to U$ is a differentiable fiber bundle by Ehresmann's theorem. We may thus replace $U$ by our bouquet of circles and $Z_U$ by its inverse image. Consider the exact sequence of the pair
\[
H^{d-1}(H)\to H^d(Z_U,H)\to H^d(Z_U)\to H^d(H).
\]
Cutting the bouquet at its vertex, we obtain one cylinder with fiber $H$ over each edge. The degree $d$ cohomology of a cylinder relative to its two ends is $H^{d-1}(H)$ by suspension. Thus, giving an element of $H^d(Z_U,H)$ amounts to giving one class in $H^{d-1}(H)$ for each edge, just as above. The first map in the sequence takes the difference of the restrictions to the two ends, where we identify the fibers by transport along the edge. Its image therefore consists of the coboundaries. Hence, we have an identification
\[
H^1(U,V)\cong\ker(H^d(Z_U)\to H^d(H)).
\]
This identification is compatible with restriction to a circle. Indeed, if we subdivide a path, we recover the class on the whole path by transporting the classes on the pieces back to the initial point and adding them.

In particular, by \eqref{eq:circlekernel}, a class in $K_L$ restricts to zero above each $C_s$, and hence above a small punctured disk about $s$. By Mayer--Vietoris, we can glue our class on $Z_U$ to the zero class above each of the disks. The resulting class on $Z$ still restricts to zero on $H$, proving \eqref{eq:Kimage}. Note that we only used the fiber bundle description over the punctured disks.

For $d=1$, this already gives \eqref{eq:Kupper}. Suppose for now that $d\ge 2$. To bound the dimension of the right-hand side of \eqref{eq:Kimage}, we first observe that the exceptional divisor is $B\times\P^1$, since the two sections cutting out $B$ have the same degree. Restricting to this divisor and taking the coefficient of $[\mathrm{pt}]$ in
\[
H^d(B\times\P^1)=H^d(B)\oplus H^{d-2}(B)[\mathrm{pt}]
\]
gives a map $H^d(Z)\to H^{d-2}(B)$ with kernel $p^*H^d(X)$. Indeed, the relative cohomology groups of $(X,B)$ and $(Z,B\times\P^1)$ are isomorphic, as one sees by collapsing the indicated closed subsets to points. Suppose a class on $Z$ restricts to the pullback of a class on $B$. By the above isomorphism, the boundary of the latter class in $H^{d+1}(X,B)$ vanishes, so that we can extend it to $X$. Subtracting the pullback of this extension from our class on $Z$, we obtain a class coming from relative cohomology, and hence again from $X$. Since $p^*$ is injective by degree one, we obtain
\[
b_d(Z)\le b_d(X)+b_{d-2}(B).
\]

Next, we claim that the restriction $H^d(Z)\to H^d(H)$ is surjective. In fact, denoting by $[H]$ the class of $H$ on $X$, we will show that
\begin{equation}\label{eq:cutdual}
H^{d-2}(X)\to H^d(H),\qquad v\mapsto ([H]v)|_H
\end{equation}
is an isomorphism. The point of considering this map is that pairing $([H]v)|_H$ with a class restricted from $X$ amounts to pairing the two classes on $B$.

By weak Lefschetz applied twice, $H^{d-2}(X)$ injects into $H^{d-2}(B)$. Its image is fixed as the pencil varies, and by \eqref{AC} and induction it has the same dimension as the fixed space. Thus, it is the entire fixed space.

The pairing on this fixed space is perfect. Indeed, we apply Lemma \ref{lem:spread} to $V_{d-2}(B)$ and its dual. At a good finite fiber, the fixed vectors map isomorphically to the coinvariants by Lemma \ref{lem:split}. Equivalently, evaluation on the two fixed spaces is perfect. As this is a map of local systems, it is also perfect at our complex fiber, where by induction we may identify the dual using Poincaré duality on $B$. Thus, the pairing
\[
(u,v)\mapsto\int_B u|_B\,v|_B=\int_H u|_H\,([H]v)|_H
\]
is perfect. Since $H^{d-2}(X)\to H^{d-2}(H)$ is an isomorphism, Poincaré duality on $H$ proves \eqref{eq:cutdual}. Pulling back $[H]v$ to $Z$ now gives the desired surjectivity.

Thus, the kernel in \eqref{eq:Kimage} has dimension $b_d(Z)-b_{d-2}(X)$. We lose at least another $b_{d-2}(X)$ dimensions upon restricting to $Z_U$. Indeed, the classes
\[
f^*[\mathrm{pt}]\,p^*v,\qquad v\in H^{d-2}(X),
\]
vanish both on $H$, since $f$ is constant there, and on $Z_U$, since $H^2(U)=0$. On the exceptional divisor the coefficients of $[\mathrm{pt}]$ are $v|_B$, so that these classes span a space of dimension $b_{d-2}(X)$. Consequently,
\[
\dim K_L\le b_d(Z)-2b_{d-2}(X)\le b_d(X)+b_{d-2}(B)-2b_{d-2}(X),
\]
as desired. In view of \eqref{eq:middlecomparison}, we have equality throughout. This also holds when $d=1$, in which case both sides of \eqref{eq:cutdual} vanish.

\subsection{Comparison in families.}
It remains to obtain the isomorphisms of local systems in degrees $d-1$ and $d$. In degree $d-1$, this follows from the injection at the beginning of the proof and equality in \eqref{eq:middlecomparison}. In degree $d$, we need to identify the part of $K_L$ fixed as $L$ varies.

By equality in \eqref{eq:Kimage} and in the dimension estimates above, $K_L$ is the quotient of $\ker(H^d(Z)\to H^d(H))$ by the classes $f^*[\mathrm{pt}]\,p^*v$. Taking the coefficient of $[\mathrm{pt}]$ on the exceptional divisor therefore gives an exact sequence
\begin{equation}\label{eq:middleexact}
0\to \ker\left(H^d(X)\to H^d(H)\right)
\xrightarrow{p^*} K_L\to H^{d-2}(B)/H^{d-2}(X)\to0.
\end{equation}
Indeed, if this coefficient is the restriction of $v$ from $X$, we can subtract $f^*[\mathrm{pt}]\,p^*v$ from our representative. The resulting class comes from $X$ by the above description of the kernel of the map to $H^{d-2}(B)$. This also proves injectivity on the left, since the classes we divided out by are detected by their coefficients of $[\mathrm{pt}]$. Surjectivity on the right follows by dimensions.

Note that the kernel on the left depends only on the class $[H]$. Indeed, it is the annihilator of $[H]H^{d-2}(X)$, since
\[
\int_X x[H]v=\int_H x|_H\,v|_H
\]
and restriction to $H$ is surjective in degree $d-2$. In particular, this kernel is the same subspace of $H^d(X)$ for every choice of smooth member of our pencil.

Let us check that the maps in \eqref{eq:middleexact} respect transport. Over a small ball in the space of pencils, an isotopy of the sphere identifies the family of punctured spheres with the product of $U$ and the ball, carrying along the marked point, the bouquet, and the circles $C_s$. The family of sections over this product is smooth and proper. Thus, by Ehresmann's theorem, we can lift radial paths in the ball keeping the point of $U$ fixed, transporting the cylinders along with their two ends. The identification with relative cohomology respects this transport, as does the calculation with the marked covers. Indeed, at each finite level the rigidified roots in Section \ref{subsec:move} give a family of marked torsors étale locally, so that the exponents obtained by lifting paths are locally constant.

Note also that the map to $H^d(Z_U)$ in \eqref{eq:Kimage} is simply restriction. In particular, we need no compatible choice of the extensions given by Mayer--Vietoris. The remaining maps are induced by maps of smooth proper families and the point class of $\P^1$.

It follows that the image of the kernel on the left of \eqref{eq:middleexact} is fixed as $L$ varies. By \eqref{rec} and equality of dimensions in degree $d$, this accounts for all of $K^{\ct}$. Moreover, by \eqref{eq:cutdual} we have
\[
H^d(X)=\ker(H^d(X)\to H^d(H))\oplus [H]H^{d-2}(X),
\]
giving precisely the two summands in \eqref{rec}. Finally, since the function field of the original base is infinite, after shrinking the base we can choose a pencil in the required open and pull back along this choice, taking as our section the marked member at $0$. This completes the induction.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}, part (iv)]
After excluding finitely many primes, including those above $\ell$, we take a smooth projective model of $Y$ over the resulting open subset of the spectrum of the ring of integers. By Proposition \ref{prop:comparison}, after possibly excluding finitely many more primes, the ranks of the $V_i$ agree with the Betti numbers of $Y(\C)$. On the other hand, at each remaining finite prime, these ranks are the degrees of the $P_i$ by Section \ref{sec:pencil}.
\end{proof}

\begin{rem}
For a pencil of plane cubics, the term on the right of \eqref{eq:middleexact} consists of the functions on the nine base points modulo constants. The kernel on the left is zero since a line has non-zero degree on a cubic. Thus, all eight dimensions of $K_L$ come from the base, and we recover $b_2(\P^2)=8+2-9=1$.
\end{rem}

\end{document}